\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in,footskip=29pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,booktabs,enumitem,caption}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage[hidelinks,bookmarksnumbered,hypertexnames=false,
  pdftitle={Parallel Reachability in Near-Linear Work and O(n to the 0.49) Span},
  pdfsubject={Parallel algorithms for single-source reachability in directed graphs}]{hyperref}
\setlist{leftmargin=1.75em,itemsep=2pt,topsep=4pt,parsep=0pt}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{claim}[theorem]{Claim}
\newcommand{\para}[1]{\par\addvspace{1.3ex plus .2ex minus .15ex}\noindent\textbf{#1.}\enspace}
\newcommand{\soft}{\widetilde O}
\newcommand{\tc}{\operatorname{TC}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\Rplus}{R^{+}}
\newcommand{\Rminus}{R^{-}}
\newcommand{\EXP}{\mathbb{E}}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\To}{\rightsquigarrow}
\newcommand{\order}{\prec}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\eqn}[1]{\eqref{#1}}
\newcommand{\secref}[1]{Section~\ref{#1}}
\newcommand{\lemref}[1]{Lemma~\ref{#1}}
\newcommand{\clmref}[1]{Claim~\ref{#1}}
\newcommand{\thmref}[1]{Theorem~\ref{#1}}
\newcommand{\figref}[1]{Figure~\ref{#1}}
\newcommand{\algref}[1]{Algorithm~\ref{#1}}
\newcommand{\tabref}[1]{Table~\ref{#1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\appref}[1]{Appendix~\ref{#1}}
\newcounter{procedure}
\newenvironment{procedure}[2]{\par\addvspace{1.6ex}\noindent\begin{minipage}{\linewidth}\small
  \refstepcounter{procedure}\label{#1}\hrule height .6pt\relax\vspace{4pt}
  \textbf{Algorithm \theprocedure.}\enspace #2\par\vspace{3pt}\hrule\vspace{3pt}
}{\par\vspace{3pt}\hrule height .6pt\end{minipage}\par\addvspace{1.6ex}}
\newenvironment{steps}{\begin{enumerate}[leftmargin=1.8em,label=\arabic*.,labelsep=.65em,topsep=1pt,itemsep=1.5pt]}{\end{enumerate}}
\newenvironment{substeps}{\begin{enumerate}[leftmargin=1.95em,label=(\alph*),labelsep=.55em,topsep=1pt,itemsep=1.5pt]}{\end{enumerate}}

\begin{document}
\raggedbottom
\pdfbookmark[1]{Title and abstract}{title}

\begin{center}
  {\LARGE\bfseries Parallel Reachability in Near-Linear Work\\[3pt]
and $O(n^{0.49})$ Span\par}
  \vspace{10pt}
  {\large
  \begin{tabular}{@{}c@{\hspace{3.4em}}c@{}}
    Nairen Cao & Zihui Liu\\[2pt]
    {\small\ttfamily\href{mailto:caonairen@sufe.edu.cn}{caonairen@sufe.edu.cn}} &
    {\small\ttfamily\href{mailto:240320049@fzu.edu.cn}{240320049@fzu.edu.cn}}
  \end{tabular}\par}
  \vspace{4pt}
  {\normalsize Shanghai University of Finance and Economics, Shanghai, China\par}
  \vspace{6pt}
  {\normalsize December 24, 2026\par}
\end{center}

\begin{abstract}
We give a randomized parallel algorithm for single-source reachability in directed graphs with $n$ vertices and $m$ edges. The algorithm always returns the exact reachable set, uses $\soft(m+1)$ work in the worst case, and has $O(n^{0.49})$ span with high probability. With near-linear work, Jambulapati, Liu, and Sidford (FOCS 2019) achieved $n^{1/2+o(1)}$ span. Ashvinkumar et al.\ (ICALP 2026) improved this exponent for $m\ge n^{1+\Omega(1)}$. Our improvement holds even when $m=\Theta(n)$.

\end{abstract}

\section{Introduction}\label{sec:intro}

Given a directed graph $G=(V,E)$ and a source $s_0\in V$, the \emph{single-source reachability} problem asks for the set of vertices reachable from $s_0$. Write $n=|V|$ and $m=|E|$. A sequential search takes $O(n+m)$ time. Parallel breadth-first search (BFS) matches this work bound up to logarithmic factors, but can require $n-1$ rounds even on a directed path. Repeated squaring of the adjacency matrix gives polylogarithmic span at the cost of computing reachability for all pairs. The challenge is to reduce the span while keeping the work near linear.

Fineman~\cite{Fin} gave the first parallel algorithm with near-linear work and polynomially sublinear span. Jambulapati, Liu, and Sidford~\cite{JLS} improved the span from $\soft(n^{2/3})$ to $n^{1/2+o(1)}$. Both algorithms add \emph{shortcuts}, edges joining pairs already connected by directed paths. The shortcuts preserve reachability and reduce the number of rounds of breadth-first search.

Recently, Ashvinkumar, Bernstein, Probst Gutenberg, and Saranurak~\cite{ABGS} obtained a polynomial improvement over the square-root bound when $m\ge n^{1+\Omega(1)}$. Their algorithm uses the additional work available on denser graphs to compute the transitive closures of small subgraphs. When $m=\Theta(n)$, even writing down these closures can exceed the work budget. In particular, the span bound of~\cite{ABGS} is still $n^{1/2+o(1)}$ in this regime.

\begin{quote}
\itshape Is there a constant $\delta>0$ such that single-source reachability can be solved in near-linear work and $O(n^{1/2-\delta})$ span on every directed graph?
\end{quote}

\subsection{Our result}\label{sec:result}

We answer this question in the affirmative.

\begin{theorem}[Single-source reachability]\label{thm:main}
Let $G$ be a directed graph on $n$ vertices given by a list of $m$ edges, and let $s_0$ be a vertex of $G$. There is a randomized PRAM algorithm that reports all vertices reachable from $s_0$ using
\[
                  O\big((m+1)\log^C(2n)\big)\ \text{work}
        \qquad\text{and}\qquad
                  O(n^{0.49})\ \text{span}
\]
for an absolute constant $C$. The answer is always correct. The work bound holds in the worst case and the span bound holds with high probability.
\end{theorem}

The algorithm returns a list that includes the source. Producing a Boolean vector indexed by all $n$ vertices takes $O(n)$ additional work. A second call on the reverse graph also reports all vertices that can reach $s_0$, with the same asymptotic bounds.

\begin{table}[t]
\centering\small
\caption{Span of randomized algorithms for single-source reachability with $\soft(m)$ work when $m=\Omega(n)$. Here $\omega$ denotes a matrix multiplication exponent achievable in polylogarithmic span.}
\label{tab:bounds}
\renewcommand{\arraystretch}{1.24}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Algorithm & Arbitrary density & $m=\Theta(n)$\\
\midrule
Fineman~\cite[Cor.~5.2]{Fin} & $\soft(n^{2/3})$ & $\soft(n^{2/3})$\\
Jambulapati et al.~\cite[Thm.~1]{JLS} & $n^{1/2+o(1)}$ & $n^{1/2+o(1)}$\\
Ashvinkumar et al.~\cite[Thm.~1]{ABGS} &
$(n^{\omega+o(1)}/m)^{1/(2\omega-2)}$ & $n^{1/2+o(1)}$\\
\thmref{thm:main} & $O(n^{0.49})$ & $O(n^{0.49})$\\
\bottomrule
\end{tabular*}
\end{table}

\tabref{tab:bounds} compares the span bounds at near-linear work. For $m=\Theta(n^{1+\gamma})$, the exponent in~\cite{ABGS} is $1/2-\gamma/(2\omega-2)+o(1)$. Hence \thmref{thm:main} improves the exponent for every fixed $0\le\gamma<(\omega-1)/50$. For $\gamma>(\omega-1)/50$, the bound of~\cite{ABGS} is stronger.

\subsection{Approach}

Consider the path $v_1\to v_2\to\cdots\to v_B$. Its $B-1$ edges describe $\binom B2$ nontrivial reachable pairs. In the transitive closure, a search entering at $v_i$ can reach the entire suffix $v_i,\ldots,v_B$ in one hop. Suppose the search enters successively at $v_B,v_{B-1},\ldots,v_1$. Scanning the corresponding suffix in each round takes $\Theta(B^2)$ work, although each round discovers just one vertex.

For a path, it suffices to remember the leftmost vertex reached so far. Our main contribution is an algorithm for the analogous problem on a directed acyclic graph (DAG). Each BFS frontier supplies a set of starting vertices. We must report all their descendants that have not been reported in earlier rounds. This requires simultaneous bounds on the total work over all frontiers and the span of each frontier.

To bound the work, we group unreached vertices by their first unreached descendant in a random order. Whenever a round visits a group, each member either becomes reachable or loses its chosen descendant. With high probability, each vertex changes its choice only logarithmically often. To bound the span, we cover vertices by chains and find the first reachable position on each chain. We compute the chains once per DAG using the sequential minimum-cost flow algorithm in Wice's preprint~\cite[Theorem~7.1]{Wice}. Within each stage these computations run in parallel across DAGs.

In the sparse case, the closures of DAGs of size $B$ reduce the number of frontiers by a factor of about $\sqrt B$ relative to~\cite{JLS}. A search taking $\sqrt B$ span per frontier would cancel this gain. \secref{sec:overview} explains how we reduce the span per frontier to $B^{10/21}$ up to subpolynomial factors.

\subsection{Related work}

\para{Shortcuts and parallel reachability}
The use of shortcuts in parallel graph algorithms goes back to Ullman and Yannakakis~\cite{UY}. Kogan and Parter~\cite{KP22} showed that $\soft(n)$ shortcuts suffice to reduce all finite distances to $\soft(n^{1/3})$. For parallel reachability, the work and span needed to construct and use the shortcuts are also part of the bound. Haeupler, Roeyskoe, and Zhang~\cite{HRZ} study the complexity of certifying shortcut sets. Our construction builds on the recursive pivot partitions of~\cite{JLS,ABGS} and the reduction to shallow graphs of Haeupler, Jiang, and Saranurak~\cite{HJS}, which uses directed low-diameter decompositions~\cite{ABC}.

\para{Implicit shortcuts and chains}
Hoppenworth, Li, Mahabadi, and Tarnawski~\cite{HLMT} use implicit representations to obtain $n^{1/3+o(1)}$ passes for semi-streaming reachability. In the work--span model every repeated inspection of a stored edge contributes to the work. We bound the sum of these costs over all frontiers. Our use of chains draws on work on directed shortcuts, chain covers, and maximum coverage by chains~\cite{KP23,Cac,KP24,CGJT}. We interpret the positions on a chain as times and use the earliest-arrival and latest-departure formulations of temporal paths~\cite{Wu}.

\para{Organization}
Sections~\ref{sec:pre} and~\ref{sec:overview} give the preliminaries and an overview of the proof. \secref{sec:outer} reduces reachability to bounded searches with implicit shortcuts. Sections~\ref{sec:incremental}--\ref{sec:temporal} implement these searches, and \secref{sec:final} proves \thmref{thm:main}. The appendices contain the graph decompositions and implementation details.

\section{Preliminaries}\label{sec:pre}

\para{Model and notation}
We use a randomized parallel random-access machine (PRAM) with logarithmic word size. The \emph{work} is the total number of operations and the \emph{span} (or \emph{depth}) is the length of a longest chain of dependent operations. We assume that the input length and vertex identifiers are polynomially bounded in the number of input vertices. The notation $\soft(\cdot)$ suppresses polylogarithmic factors. Sorting, prefix sums, and batched dictionary operations on $a$ records take $\soft(a)$ work and polylogarithmic span.

Let $n_0,m_0$ denote the input sizes in \thmref{thm:main}. We remove loops, duplicate edges, and isolated vertices other than the source. The remaining sizes satisfy $n\le 2m+1$ and $m\le n^2$. By \appref{sec:implementation} we may assume $\log(2n_0)=O(\log(2n))$. Logarithms are binary. In all subproblems $\soft(\cdot)$ hides powers of $\log(2n)$, whereas the $n^{o(1)}$ factors in the span may be larger.

An event holds \emph{with high probability} if it occurs with probability at least $1-n^{-c}$ for any fixed $c>0$, by an appropriate choice of constants. All subproblems use this same $n$.

\subsection{Reachability and shortcuts}

For a digraph $G=(V,E)$ we write $u\To_G v$ if $G$ contains a directed path from $u$ to $v$. We allow paths of length zero. For $S\subseteq V$, let
\[
  \Rplus(G,S)=\{v:\exists u\in S,\ u\To_G v\},
  \qquad
  \Rminus(G,S)=\{v:\exists u\in S,\ v\To_G u\}.
\]
We omit braces for singletons. The distance $\dist_G(u,v)$ is the minimum number of edges on a path from $u$ to $v$, or $\infty$ if no such path exists. The diameter is the largest finite distance. The transitive closure $\tc(G)$ has an edge $(u,v)$ for every $u\To_G v$. A \emph{shortcut set} $H\subseteq E(\tc(G))$ has \emph{hopbound} $d$ if $G\cup H$ has diameter at most $d$.

Write $G[X]$ for the subgraph induced by $X\subseteq V$. A set $X$ is \emph{convex} if every directed path with endpoints in $X$ lies in $X$. A topological order $\order$ of a DAG places the tail of each edge before its head. Every interval in this order is convex. For any vertex $v$ in any digraph, both $\Rplus(G,v)$ and $\Rminus(G,v)$ are convex.

\subsection{Implicit representation}

Following~\cite{HLMT}, we store explicit edges $E_0$ on $V$ and a family $\mathcal D$ of DAGs on subsets of $V$. Each $D\in\mathcal D$ is a \emph{block}. Its stored edges are its \emph{base edges}.

Blocks may overlap, and we store a topological order for each one. A single hop can use an explicit edge or traverse a path in one block. Thus distances refer to the graph with edge set
\[
                    E_0\ \cup\ \bigcup_{D\in\mathcal D} E(\tc(D)).
\]
The stored representation has size $|V|+|E_0|+I+M_{\mathcal D}$, where
\[
           I=\sum_{D\in\mathcal D}|V(D)|,\qquad
           M_{\mathcal D}=\sum_{D\in\mathcal D}|E(D)|.
\]
Replacing each closure by its base edges preserves reachability but can increase distances.

\para{Restriction}
To restrict the representation to $X$, retain the explicit edges with both endpoints in $X$ and replace each $D$ by $D[X\cap V(D)]$, abbreviated $D[X]$. In general,
\[
                    \tc(D[X])\subseteq \tc(D)[X].
\]
For example, on the path $a\to b\to c\to d$, the right-hand side contains $(a,d)$ for $X=\{a,d\}$, whereas the left-hand side does not. Equality holds whenever $X\cap V(D)$ is convex in $D$. The ordered construction in \appref{sec:pivots} uses convex restrictions. The directed partition in \appref{sec:partition} requires a separate argument for paths that leave a part.

\subsection{Minima under a random order}

We use the following fact twice, for sets of descendants in \secref{sec:incremental} and for sets of possible starting vertices in \secref{sec:groups}.

\begin{lemma}\label{lem:records}
Let $\pi$ be a uniform random permutation of a universe of polynomial size. Fix polynomially many nested sequences of nonempty subsets independently of $\pi$. With high probability, the element of minimum rank under $\pi$ changes $O(\log n)$ times along each sequence.
\end{lemma}
\begin{proof}
Consider one sequence, reversing it if necessary to make it increasing. Starting with the empty set, insert the new elements at each step in a fixed order. The rank of the $j$th inserted element among the first $j$ elements is uniform on $\{1,\ldots,j\}$. These ranks are independent, since the insertion ranks determine the relative permutation bijectively. The minimum changes only at an insertion of rank one. The expected number of such insertions is a harmonic sum, hence $O(\log n)$. A Chernoff bound and a union bound over the sequences conclude the proof.
\end{proof}

\section{Technical overview}\label{sec:overview}

We describe the algorithm for $m=\Theta(n)$ and explain the choice of the exponent in \thmref{thm:main}. We suppress polylogarithmic factors in the work and $n^{o(1)}$ factors in the span. We begin with a DAG in a given topological order. By splitting high-degree vertices into directed trees, we may assume that the degree is bounded (\appref{sec:degree}).

\subsection{The cost of using an implicit shortcut}

The shortcut construction of Jambulapati, Liu, and Sidford~\cite{JLS} partitions a graph according to reachability to and from sampled pivots. Late in the recursion, each pivot has few ancestors and descendants within its subproblem. Ashvinkumar et al.~\cite{ABGS} add the transitive closure of each such set, allowing a path within the set to be traversed in one hop.

Let $B$ bound the size of these sets. By \lemref{lem:orderedpass}, the hopbound is about $\sqrt{n/B}$ and the sum of the set sizes is $\soft(n)$. Since the degree is bounded, we can store all the induced DAGs as blocks in $\soft(n)$ work. Each BFS step now requires a reachability computation in the blocks meeting the current frontier.

Suppose we preprocess each block in time proportional to its size and spend $L$ span per BFS step. Preprocessing all blocks of a stage in parallel gives a span bound of
\begin{equation}\label{eq:overviewspan}
        \underbrace{B}_{\text{preprocessing}}
           + \underbrace{\sqrt{n/B}}_{\text{number of steps}}\,
             \underbrace{L}_{\text{span per step}} .
\end{equation}
For $L=\sqrt B$ the second term is $\sqrt n$ for \emph{every} choice of $B$. We first bound the work over all steps and then show how to make $L$ polynomially smaller than $\sqrt B$.

\subsection{Bounding the total work of successive searches}

Let $D$ be one block. If the first $j$ frontiers submit sets $S_1,\ldots,S_j$ to $D$, define
\[
             Y_j=\Rplus(D,S_1\cup\cdots\cup S_j),\qquad Y_0=\varnothing.
\]
At step $j$ we need only report $Y_j\setminus Y_{j-1}$. Every vertex of $Y_{j-1}$ has already been reached via this block at an earlier step.

Fix a uniformly random ordering of $V(D)$. Just before step $j$, let $U=V(D)\setminus Y_{j-1}$ and assign to each $x\in U$ its minimum-rank descendant in $U$,
\[
         f_U(x)=\arg\min\{\rank(y): y\in U,\ x\To_D y\}.
\]
This is defined since $x$ reaches itself. Group together the vertices with the same minimum. If a search enters the class with minimum $z$, it necessarily reaches $z$. Thus every vertex in the class either becomes reachable in this step or must choose a new minimum. This observation allows us to search the entire class even when only a few of its vertices are reached.

The same property of random orderings (\lemref{lem:records}) bounds two different costs.
\begin{itemize}
\item \emph{Across steps.} For fixed $x$, the sets $\Rplus(D,x)\cap U$ shrink as the search proceeds. Hence $x$ changes minimum only $O(\log n)$ times with high probability.
\item \emph{Within one step.} Along a fixed path in $U$, the sets of available descendants shrink as we move forward. The path therefore crosses only $O(\log n)$ classes with high probability. We can search all classes receiving new starts in parallel, passing the results to the next classes in successive rounds.
\end{itemize}
Both applications use paths and frontiers fixed independently of the ordering. The graph determines the exact frontiers, and we can fix a witness path for each reachable pair in advance.

Two details are essential. First, a path to a new minimum may leave the set of vertices being updated. At the first exit edge, the minimum stored at its head is unchanged and accounts for the rest of the path (\secref{sec:repair}). Second, all pivot searches in a block share one ordering. The first time a search examines the class of $x$, it reaches the common initial minimum of $x$. Only polylogarithmically many searches reach that vertex in a stage.

We are left with forward and backward reachability queries on subsets $X$ of a fixed DAG. The total size $\sum_X |X|$, counting repetitions, is nearly linear in the size of the block. It remains to answer a query of size $x=|X|$ in nearly linear work in $x$ and span at most $L$.

\subsection{From subset queries to first arrivals}

For $x<L^2$, the square-root-span algorithm on the subset suffices. For $x\ge L^2$, we can afford $L^2$ additional work per query. We use it to exploit a chain decomposition computed once for $D$.

A \emph{chain} is a list of vertices in which each vertex reaches the next. Using a minimum-cost circulation, we obtain at most $B/L$ disjoint chains such that every path contains at most $L$ vertices outside their union (\lemref{lem:chains}). The circulation is computed on the entire block. For a query on $X$, we retain the subsequence of each chain in $X$. Consecutive retained vertices may be connected by a path leaving $X$. The subset algorithm in \secref{sec:incremental} permits precisely this use of additional edges witnessed in $D$.

The reachable vertices of a chain form a suffix. It therefore suffices to find the first reachable position on each chain. The decomposition supplies labels from $0$ to $L$ that never decrease along a path and increase at every uncovered vertex. Hence there are at most $L+1$ layers to process in sequence.

Within a layer, interpret positions in topological order as times and each chain as a temporal vertex. An edge from the fifth vertex of one chain to the third vertex of another is usable if we reach the first chain by its fifth position. Taking the edge lets us enter the second chain at its third position. The two endpoints specify a departure time and an arrival time. Our task is to find the earliest arrival at each temporal vertex.

\para{Processing several first arrivals together}
Let $w$ be the number of chains and $b$ the number of layers. Regardless of the number of edges, there are at most $w$ first arrivals. We try to solve an interval of events under the assumption that it contains at most $s$ first arrivals. If the interval contains more, we bisect it and solve the halves in order. At any depth of bisection at most $w/s$ intervals can exceed the bound.

Even an interval with very few first arrivals may contain many edges. We use random minima to group consecutive edges of paths that realize first arrivals. For each group, at selected arrival times we store the latest time one can start and still meet the corresponding deadline. Binary search on the deadlines narrows the candidates for the earliest feasible arrival to a short list. We then solve a single reachability problem on the union of the selected edges. Since an earlier arrival can always wait, we need only one time per destination.

Preparing these lists separately for each interval would be too expensive. We group the intervals into larger ones with a limit of $s^2$ first arrivals and share the preparation cost. \lemref{lem:temporal} gives span $\soft(b+s+w/s)$ and work $\soft((b+s+w/s)s^{10})$ in addition to the near-linear cost of processing the input.

\subsection{Choosing the parameters}\label{sec:examplebudget}

We have $b\le L+1$ and $w\le B/L$. To obtain span $\soft(L)$, it suffices to have $s\le L$ and $B/(Ls)\le L$. The extra work is then $\soft(Ls^{10})$, which we can afford even for a query of size $L^2$ if $Ls^{10}\le L^2$. Setting $B/(Ls)=L$ and $Ls^{10}=L^2$ gives
\[
       B=sL^2,\qquad L=s^{10},\qquad
       \text{and hence}\qquad B=s^{21},\quad L=B^{10/21}.
\]
Substituting in~\eqn{eq:overviewspan}, we obtain
\[
                    B+\sqrt{n/B}\,B^{10/21}
                    = B+\sqrt n\,B^{-1/42}.
\]
Balancing the two terms gives $B=n^{21/43}$. The gap between $21/43$ and $0.49$ allows us to extend the algorithm to graphs with cycles.

\subsection{From ordered DAGs to general digraphs}

For an arbitrary digraph, a directed low-diameter decomposition~\cite{ABC,HJS} yields an ordered DAG on parts of the graph. An edge is \emph{preserved} if the part containing its tail can reach the part containing its head in the DAG. An implicit edge can stand for a long path within a block. Bounding the probability of cutting each base edge separately would introduce a factor proportional to the path length. Instead, as long as the path remains intact, its first vertex can reach every other vertex on it in one implicit hop, and each can reach the last vertex in one hop. \appref{sec:partition} uses this observation to bound the loss probability independently of the path length.

Let $\beta$ denote the ordered hopbound and choose a search radius $P$ about $n^{0.0015}$ times $\beta$. The decomposition loses each edge with probability at most $1/(8P)$. A fixed path of length $d$ therefore has at most $1+d/(8P)$ preserved runs in expectation. Each run can be replaced by $O(\beta)$ hops, and each lost edge is still available at unit cost. The resulting distance is $O(\beta+(\beta/P)d)$ with constant probability. Parallel repetition gives this bound for all pairs with high probability.

Since $\beta/P$ is polynomially small, a constant number of passes suffices to bring the diameter on the original vertices below $P$. The larger search radius increases the span by a factor of $n^{0.0015+o(1)}$. The inequality $21/43+0.0015<0.49$ absorbs this increase. \secref{sec:outer} gives the parameters for arbitrary densities.

\section{From bounded searches to single-source reachability}\label{sec:outer}

We reduce single-source reachability to a sequence of bounded searches. We state the search guarantee in \secref{sec:parameters} and prove it in Sections~\ref{sec:incremental}--\ref{sec:temporal}. The proofs of the two graph decompositions appear in Appendices~\ref{sec:pivots} and~\ref{sec:partition}.

\subsection{Parameters and bounded searches}\label{sec:parameters}

After compaction, set $R=\ceil{1+m/n}$ and $s=\ceil{n^{1/43}}$. We assume $n$ is sufficiently large, using ordinary search for bounded $n$. The parameter $R$ is the average amount of work available per vertex up to logarithmic factors. Use the following choices throughout all passes.

\begin{table}[ht]
\centering\small
\caption{Parameters of the two cases. $B$ bounds the number of vertices in a block up to logarithmic factors. $L$ bounds the span per frontier up to $n^{o(1)}$.}
\label{tab:parameters}
\renewcommand{\arraystretch}{1.25}
\begin{tabular*}{.96\linewidth}{@{\extracolsep{\fill}}llll@{}}
\toprule
Case & How closures are stored & $L$ & $B$\\\midrule
$R<s^2$ & Implicitly, by a base DAG & $\ceil{s^{10}/\sqrt R}$ & $sL^2$\\
$R\ge s^2$ & Explicitly, by a list of pairs & $1$ & $s$\\\bottomrule
\end{tabular*}
\end{table}

In either case put $A=1+\sqrt{n/B}$. As $B=sL^2$ in both rows and $L=O(s^{10})$,
\begin{equation}\label{eq:basic}
     AL=L+\sqrt{n/s}=O(n^{21/43}),\qquad
     A=\Omega(n^{11/43}).
\end{equation}
In the implicit case $s^9\le L\le 2s^{10}$ and $RB=O(s^{21})$. The threshold for subset queries will be $T=L^2$. We use $B$ only as a size bound, so constant factors in rounding cause no change.

A bounded search can have several starts, each with a nonnegative integer release time. The arrival time at $v$ is the minimum of release time plus distance to $v$ over all starts. A search reports these times through radius $r_0$. A stage consists of searches run concurrently, in either direction. We call the number of these searches reaching a vertex its overlap.

\begin{lemma}\label{lem:metric}
Suppose the maximum overlap in a stage is $\log^{O(1)}n$. In the implicit case the base DAGs have order $\soft(B)$ and maximum total degree $O(R)$. Given $J_1$ releases, all bounded searches in the stage take, with high probability,
\begin{equation}\label{eq:metric}
     \soft(|E_0|+|V|+RI+J_1)\ \text{work},\qquad
     \soft(RB)+(1+r_0)Ln^{o(1)}\ \text{span}.
\end{equation}
With explicit edges alone the span is $\soft(1+r_0)$.
\end{lemma}

Initialization is included in this bound. In particular the term $\soft(RB)$ in the implicit case is paid once for the stage. The proof in \secref{sec:incremental} uses only searches on subsets of one block.

\subsection{Two graph constructions}

\para{Ordered DAGs}
Let $Q$ have $N$ vertices and $M$ edges in a given topological order. For a pivot $p$ in a subgraph $H$, its two search sets are $\Rminus(H,p)$ and $\Rplus(H,p)$. We call these its ancestors and descendants, respectively, including $p$ itself.

\begin{lemma}\label{lem:orderedpass}
Let $B\ge 1$. There is a randomized construction of shortcuts for $Q$ of hopbound
\[
                         \beta=(1+\sqrt{N/B})n^{o(1)}
\]
with high probability. It adds $\soft(N)$ explicit edges and block vertex occurrences in total, and $\soft(N+M)$ base edges. Each new block is induced in $Q$ on $\soft(B)$ vertices.

The construction uses polylogarithmically many stages of bounded searches of radius $2\beta+1$ in disjoint convex pieces, in both directions. With high probability each vertex is visited by only $\log^{O(1)} n$ searches at a stage. The work outside the search stages is $\soft(N+M)$. If each stage, including initialization, takes work $W$ and span $F$, the total work is $\soft(N+M+W)$ and the span is $\soft(1+F)$. The costs of explicitly computing or scanning closures, if used, are additional.
\end{lemma}

In brief, we merge consecutive intervals of the order. The diameter bounds for two children imply a bound on the search radius needed in the parent. We sample pivots and divide the parent according to which pivots reach each vertex and which it can reach. At early levels we add ordinary edges incident to a pivot. At late levels the ancestor and descendant sets are small, so we use their full closures. Appendix~\ref{sec:pivots} proves the hopbound by tracking the pieces of one fixed path.

\para{Arbitrary directed graphs}
Let $G$ be the current represented graph. Fix a polynomially bounded $P\ge 1$ and let
\[
                         D_0=\ceil{C_3P\log^2(2n)}.
\]
We construct an ordered partition of $V(G)$ and an explicit DAG $Q$ having one designated vertex for each part, as well as auxiliary vertices. Write $\mathcal P(x)$ for the vertex of $Q$ representing the part of $x$. Call an edge $(x,y)$ of the represented graph preserved by the partition if $\mathcal P(x)\To_Q\mathcal P(y)$, allowing equality.

\begin{lemma}\label{lem:partition}
Every part has a center that can reach and be reached from all its members in $G$. A path between part vertices in $Q$ implies reachability between their centers in $G$. For every fixed unit edge $(x,y)$ of the represented graph,
\begin{equation}\label{eq:loss}
            \Pr[\mathcal P(x)\not\To_Q\mathcal P(y)]\le 1/(8P).
\end{equation}
The DAG has $\soft(|V|+I)$ vertices and $\soft(|V|+|E_0|+I+M_{\mathcal D})$ edges. The construction uses polylogarithmically many stages of searches as in \lemref{lem:metric} with $r_0=O(D_0)$. Its other operations use near-linear work in the representation and polylogarithmic span.
\end{lemma}

The construction in Appendix~\ref{sec:partition} recursively cuts by directed balls. An implicit edge can stand for a long path in a block. We charge the chance of losing that edge at a cut by considering the two endpoints and the first ball meeting the path. This gives~\eqn{eq:loss} independently of the path length.

\subsection{Implementing the ordered construction}\label{sec:ordered}

A pass will produce an explicit ordered DAG with $\soft(n)$ vertices and $\soft(Rn)$ edges. We explain how to apply \lemref{lem:orderedpass} to it within the work bound.

\para{Implicit case}
Before applying \lemref{lem:orderedpass}, we replace high-degree vertices by directed trees. The resulting DAG has $\soft(n)$ vertices of maximum total degree $O(R)$ and preserves reachability between representatives of the original vertices (\appref{sec:degree}). Since every block is induced in this DAG, the same degree bound holds for its base edges regardless of how many explicit shortcuts have been added.

\para{Explicit case}
Compute the transitive closure of a block of order $u$ by repeated Boolean squaring of its reflexive adjacency matrix. One square takes $O(u^3)$ work by evaluating all triples in parallel and reducing by endpoint pair. The span of the closure is polylogarithmic. The orders sum to $\soft(n)$ and each is $\soft(s)$. Consequently
\begin{equation}\label{eq:cubic}
                      \sum_{\text{blocks}}\soft(u^3)
                     \le\soft(ns^2)\le\soft(nR).
\end{equation}
This also pays for storing all pairs.

\para{A small ordered instance}
We will use the same argument once more in \secref{sec:static}. On a separate ordered DAG with $x$ vertices and $e$ edges, use \lemref{lem:orderedpass} at scale \emph{one}, materialize the closures, and run a bounded search from the given seeds. The blocks have polylogarithmic order, so the work is $\soft(x+e)$ and the span is $(1+\sqrt x)n^{o(1)}$. All the searches in this construction use ordinary breadth-first search, so the bound is independent of \lemref{lem:metric}.

\subsection{The algorithm}\label{sec:passes}

We choose the radius so that each pass reduces the contribution of the original distance by a factor of about $n^{0.0015}$. This is affordable since $21/43+0.0015<0.49$. After $500$ passes the remaining contribution is about $n^{1/4}$, below $A$ by~\eqn{eq:basic}.

Set $P=\ceil{A n^{0.0015}}$. In \lemref{lem:orderedpass} take a common computable hopbound $\beta=A n^{o(1)}$ for the $\soft(n)$ vertices in any ordered construction. For instance use~\eqn{eq:betascale} with an upper bound $n\log^{C}(2n)$ on the population. A fixed $C$ suffices by the size analysis below. All polynomial scales can be rounded using integer power comparisons.

\begin{procedure}{alg:overall}{Single-source reachability}
\begin{steps}
\item Start with the compacted input as the current graph.
\item Repeat the following pass $500$ times. Freeze the current graph and run $C_6\log(2n)$ independent trials on it in parallel.
\begin{substeps}
\item Apply \lemref{lem:partition} with parameter $P$ to form an ordered DAG on the parts and auxiliary vertices.
\item Shorten a fresh copy of this DAG by \lemref{lem:orderedpass} at scale $B$, using \secref{sec:ordered}.
\item Join the center of each part in both directions to its members and to its representative in the shortened DAG.
\end{substeps}
Add the union of the trials' new vertices, edges and blocks to the current graph.
\item Search from the source through radius $P$. Project the result onto the original vertices, verify it and restore identifiers.
\end{steps}
\noindent On global failure or budget exhaustion use ordinary search on the input.
\end{procedure}

\para{Reachability and size}
The paths to and from a center justify the edges incident to its members. Every traversal of a new DAG between representatives implies reachability between the corresponding centers, by \lemref{lem:partition} and soundness of shortcuts. The only links between a new DAG and the old graph go through representatives. Distinct trials have disjoint auxiliary vertices. Thus every new path between old vertices implies an old path between them. No old edge is deleted.

Inductively the representation has $\soft(n)$ vertices and block vertex occurrences, and $\soft(Rn)$ explicit and base edges. Indeed \lemref{lem:partition} gives exactly the input sizes assumed in \secref{sec:ordered}. Degree reduction preserves the order bound, and \lemref{lem:orderedpass} or~\eqn{eq:cubic} pays for each trial's additions. We take logarithmically many trials in a pass and a fixed number of passes. A fixed power of the logarithm therefore suffices throughout.

\subsection{Why a fixed number of passes suffices}

Fix a shortest path of length $c$ between two original vertices before a trial. Let $Z$ count edges of this path that the partition fails to preserve. By~\eqn{eq:loss}, $\EXP Z\le c/(8P)$. By Markov's inequality $Z\le c/(4P)$ with probability at least $1/2$. The ordered construction succeeds with high probability.

A consecutive portion of preserved edges gives a path in the ordered DAG between its endpoint parts. It can be traversed using at most $\beta+4$ hops, including two steps at either end through centers and representatives. Keep the $Z$ failed edges at their old unit cost. With constant probability the new distance $c'$ satisfies
\begin{equation}\label{eq:pass}
              c'\le (Z+1)(\beta+4)+Z
                    \le \beta+4+\frac{\beta+5}{4P}c .
\end{equation}
Independent trials and a union bound give this inequality simultaneously for all original pairs with high probability. At the next pass the chosen path can use all the auxiliary vertices and implicit edges already added.

The coefficient of $c$ in~\eqn{eq:pass} is $n^{-0.0015+o(1)}$. Starting from $c\le n-1$ and summing the geometric series, after $500$ passes we obtain
\[
            c_{\rm final}\le 2(\beta+4)+n^{1-500\cdot 0.0015+o(1)}
                         =2(\beta+4)+n^{1/4+o(1)}.
\]
By~\eqn{eq:basic}, $11/43>1/4$, and $\beta/P=o(1)$. Both terms are $o(P)$, so the final radius is sufficient. This part of the proof only bounds how far to search. We verify the returned set independently of the distance bound.

\section{Searching implicit shortcuts}\label{sec:incremental}

We prove \lemref{lem:metric}. The explicit case is ordinary BFS with sorted release times. For the implicit case we first isolate the computation needed \emph{within one block}. Recall that $R<s^2$, $L=\ceil{s^{10}/\sqrt R}$ and $B=sL^2$.

\subsection{Two operations on a block}

For a block $D$ on $u$ vertices a \emph{subset query} specifies $X\subseteq V(D)$ and seeds $S\subseteq X$. It asks for reachability from $S$ inside $X$, in either direction. We allow a fixed set of additional edges, each of which must represent a path of $D$. Thus the graph used in a query is $D^+[X]$, where $D^+$ is chosen once during preprocessing. A query on $\{a,d\}$ in the path example of \secref{sec:pre} might see a previously added edge $(a,d)$. This freedom will let us restrict chains to subsets.

\begin{lemma}\label{lem:static}
A block $D$ with $u=\soft(B)$ vertices and maximum total degree $O(R)$ can be preprocessed in $\soft(Ru)$ work and span. A subsequent subset query on $x=|X|>0$ vertices takes $\soft(Rx)$ work and $Ln^{o(1)}$ span with high probability. The graph $D^+$ satisfies
\begin{equation}\label{eq:sandwich}
             \tc(D[X])\ \subseteq\ \tc(D^+[X])\ \subseteq\ \tc(D)[X].
\end{equation}
A forward query returns $\Rplus(D^+[X],S)$. A backward query returns $\Rminus(D^+[X],S)$.
\end{lemma}

We prove this lemma in \secref{sec:static}. Its left inclusion means that a path entirely inside $X$ can always be followed. Its right inclusion means that every reported vertex has a witness in the original block. The auxiliary edges of $D^+$ are local to these queries. A restriction in a partition or a new search stage always starts from the stored base edges.

The second operation is an \emph{incremental search} on the entire block. It receives sets $S_1,S_2,\ldots$ in succession. When $S_j$ arrives it reports exactly
\[
             \Rplus\Big(D,\bigcup_{i\le j} S_i\Big)
                 \ \setminus\
             \Rplus\Big(D,\bigcup_{i<j} S_i\Big).
\]
Several such searches with separate reached sets can share one preprocessing. In one round of submissions, each search receives at most one nonempty batch. Let $J_0$ count seed entries and batch headers, and let $h$ be the maximum over vertices of the number of searches whose final reached set contains that vertex.

We require that, conditional on the block and external choices, the sequence of submissions with exact answers is independent of the private permutation used below. The caller may use the answers as sets, in canonical order when needed. The algorithm will satisfy this requirement even for adaptive choices of the next exact query.

\begin{lemma}\label{lem:incremental}
Under the hypotheses of \lemref{lem:static}, a block of order $u$ supports polynomially many incremental searches and submissions with shared initialization of $\soft(Ru)$ work and span. With high probability each round of submissions takes $Ln^{o(1)}$ span after initialization, and the total work, including initialization, is
\begin{equation}\label{eq:incwork}
                             \soft\big((1+h)Ru+J_0\big).
\end{equation}
Separate states support searches in both directions.
\end{lemma}

\subsection{Partition by minimum-rank descendants}

Preprocess the block as in \lemref{lem:static}. Give its vertices a shared uniform permutation. For one incremental search let $U$ be the set of unreached vertices just before a batch. It is predecessor closed in $D$ and in $D^+$ because the reached set is closed under descendants. Maintain
\[
        f_U(x)=\arg\min\{\rank(y): y\in U,\ x\To_D y\},\qquad
        C_z=\{x\in U:f_U(x)=z\}.
\]
The minimum exists because $x$ reaches itself. Compute $f_{V(D)}$ by a reverse topological scan once for all searches and form the inverse lists $C_z$.

For example, if $x\to y$ is a base edge in $U$, every available descendant of $y$ is also available to $x$. Hence $\rank(f_U(x))\le \rank(f_U(y))$. Along a path in $U$ the sets of unreached descendants are nested decreasingly. Thus the ranks of the minima are nondecreasing, each class is convex, and $f_U(x)=z$ implies $f_U(z)=z$. In particular, a path from $x$ to $z$ stays in $C_z$. These facts hold also using $D^+$, which has the same full reachability as $D$.

\para{Processing a batch}
Discard seeds outside $U$. Freeze $U$ and its classes during the following computation. Initially send the remaining seeds to their classes. In each synchronous step, group arrivals by class and add them to the distinct seeds accumulated there during this batch. For each class receiving new arrivals, in parallel, solve a forward subset query in $D^+[C_z]$ from all its accumulated seeds. Report each newly found vertex once, and send the heads in $U$ of its outgoing base edges to the next step. Arrivals within the class just solved or at vertices already found can be omitted.

Every reported vertex is reachable from a seed. Conversely, every base path between two members of a class remains in the class by predecessor closure and monotonicity. Thus the subset operation is exact there. In particular every class receiving an arrival has its minimum $z$ newly reached in this batch.

For each new target fix an original path from a submitted seed using the ideal answers. Every vertex of this path was unreached at the start of the batch, since a previously reached vertex on it would already have reached the target. Each consecutive portion with a common minimum takes one step after receipt of its first vertex. Any vertex discovered earlier has already sent the necessary outgoing edges. By \lemref{lem:records} applied to the nested descendant sets, all these fixed paths have $O(\log n)$ changes of minimum simultaneously with high probability. After at most one additional step there are no pending arrivals. Run to this point or signal failure on exceeding the limit.

\subsection{Updating the minima}\label{sec:repair}

Let $Y$ be the newly reached set and $U'=U\setminus Y$. An old minimum that remains unreached is still minimal. The vertices requiring a new value are exactly
\[
                           F=\{x\in U': f_U(x)\in Y\}.
\]
If $Z$ indexes the classes receiving arrivals in this batch, then
\begin{equation}\label{eq:retire}
                  \bigcup_{z\in Z} C_z
                 =\bigcup_{z\in Y} C_z
                 =Y\,\dot\cup\,F .
\end{equation}
Indeed, each class receiving an arrival reaches its minimum, and reaching any vertex reaches its minimum. Conversely, any nonempty $C_z$ with $z\in Y$ contains $z$ itself. Discovering $z$ required processing that class. This proves both equalities. Remove these inverse lists and enumerate $F$ from them.

The set $F$ need not be convex. For $x\in F$ write $d(x)=\rank(f_{U'}(x))$ for the unknown answer and compute
\begin{equation}\label{eq:boundary}
       c(x)=\min\big(\{\rank(x)\}\cup
            \{\rank(f_U(y)):(x,y)\in E(D),\ y\in U'\setminus F\}\big).
\end{equation}
The second set accounts for paths leaving $F$. In \figref{fig:repair}, for example, the missing vertex $y$ still knows that it can reach $b$. Vertex $x$ obtains that answer by inspecting just the first edge $(x,y)$. Solving reachability within $F$ alone would miss it.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[>=Stealth, every node/.style={font=\small},
 point/.style={circle,draw=black,inner sep=0pt,minimum size=6.2mm},
 changed/.style={point,fill=black!15,draw=black,thick},
 found/.style={point,fill=black!85,text=white}]
\node[changed] (x) at (0,0) {$x$};
\node[point] (y) at (1.95,0) {$y$};
\node[changed] (z) at (3.9,0) {$z$};
\node[found] (a) at (0,-1.3) {$a$};
\node[point] (b) at (1.95,-1.3) {$b$};
\node[found] (c) at (3.9,-1.3) {$c$};
\foreach \v/\w in {x/y,y/z,x/a,y/b,z/c} \draw[->,semithick,black] (\v)--(\w);
\node[anchor=west,inner sep=0pt] at (5,-.65) {%
  \renewcommand{\arraystretch}{1.15}%
  \begin{tabular}{@{}cccl@{}}\toprule
  Vertex & $f_U$ & $c$ & $f_{U'}$\\\midrule
  $x$ & $a$ & $\min\{4,2\}=2$ & $b$\\
  $z$ & $c$ & $6$ & $z$\\\bottomrule
  \end{tabular}};
\end{tikzpicture}
\caption{A nonconvex update set. The rank order is $a,b,c,x,y,z$. Submitting the dark vertices $a,c$ gives $F=\{x,z\}$ in light shading. The unchanged minimum of $y$ contributes $\rank(b)=2$ through $(x,y)$. Omitting that edge in~\eqn{eq:boundary} would give the wrong minimum for $x$.}
\label{fig:repair}
\end{figure}

\begin{claim}\label{clm:witness}
For any $x,z\in F$ with $x\To_D z$ we have $d(x)\le c(z)$. For each $x\in F$ there is a path in $D[F]$ to a vertex $z$ with $c(z)=d(x)$, along which $d$ is constant.
\end{claim}
\begin{proof}
Each term in $c(z)$ is the rank of an actual unreached descendant of $z$, which proves the inequality. Follow a base path from $x$ to $f_{U'}(x)$. All its vertices lie in $U'$ and have the same minimum as $x$. If the path remains in $F$, its last vertex attains equality. Otherwise let $z$ be the last vertex before the first exit to $y$. The minimum of $y$ is unchanged, and its contribution to $c(z)$ equals $d(x)$.
\end{proof}

Compute the minima by binary subdivision of the rank interval. Start with $F$ and $[1,u+1)$. For a subproblem on $X$ with interval $[l,r)$ split at the midpoint $m'$. Use a reverse subset query on $X$ from all $z$ with $c(z)\in[l,m')$. Recurse on the reached set with the lower interval and its complement with the upper interval. Stop at intervals of length one.

To justify the subdivision, maintain that each answer lies in the current interval and the path of \clmref{clm:witness} survives inside the subproblem. Every hit has $l\le d(x)\le c(z)<m'$ for some target $z$, since even an added edge of $D^+$ is witnessed in $D$. Conversely an answer below $m'$ has a surviving base path to a target. All vertices of that path choose the same half, proving the invariant. Only the two inclusions in \lemref{lem:static} were used. At a given depth the subproblems are disjoint. Thus the total work is $\soft(R|F|)$ and the span is $Ln^{o(1)}$. Insert the updated minima and append the vertices to their new inverse lists.

\subsection{Amortization across searches}

While a vertex remains unreached in one search, its unreached descendant sets over the successive exact batches decrease. By \lemref{lem:records} it changes minimum $O(\log n)$ times with high probability simultaneously for all vertices and searches. By~\eqn{eq:retire}, every vertex scanned during class queries or updates either becomes reached or changes its minimum in that batch. Repeated scans within one batch add at most logarithmic factors.

For a fixed vertex $x$ let $a_x=f_{V(D)}(x)$, identical for all searches. At the first charge to $x$ in any search its minimum is still $a_x$. A preceding change would already have charged $x$, and discovery would have removed it. By~\eqn{eq:retire} the search reaches $a_x$ at this first charge. Hence at most $h$ searches can charge $x$. This argument needs no independence among searches. Summing with unit cost per vertex occurrence gives
\begin{equation}\label{eq:sumx}
           \sum_{\text{subset queries }X\text{ in }D}|X|
                        =\soft(hu).
\end{equation}
Each occurrence costs $\soft(R)$ work including incident edge scans. Looking up the status of a neighbor does not scan that neighbor's list. Messages are paid for by these scans and the input charge. Together with shared preprocessing this gives~\eqn{eq:incwork}.

Use the shared initial minima and inverse lists as defaults and store only changes indexed by search and vertex. As long as a minimum $z$ remains unreached, no member of $C_z$ can leave, because reaching a member reaches $z$. Thus one can append batches to a shared initial list with a separate balanced sequence tree for each search. A removed list is never needed again in that search. Subtree counts permit parallel enumeration, and sorting groups accesses by search and vertex. No initialization proportional to $u$ is required for a new search. Performing the class queries and the disjoint reverse queries concurrently at each step proves the span bound in \lemref{lem:incremental}.

\para{Independence of submissions}
This hypothesis matters even for one search. On the star with edges $(x,y_i)$ for $1\le i\le k$, submitting the leaves in increasing order of their private ranks could force $\Omega(k)$ changes at $x$ with constant probability. A fixed order of submissions gives only $O(\log k)$ changes in expectation. In the application the permutation is used only to compute answers whose values are determined by the graph.

\subsection{Bounded searches in the represented graph}\label{sec:metric}

We now combine the blocks. Recall that an arrival time is the minimum, over starts, of release time plus distance in the represented graph. At time $t$ combine releases and proposals, discard previously reached vertices and keep the new frontier. Before the radius limit $r_0$, send each frontier vertex along its explicit edges for time $t+1$. Submit the frontier vertices belonging to a block as a single batch to its incremental search, also scheduling its new answers for $t+1$. Omit empty batches. Sorted release lists allow empty times to be skipped.

Every member of the frontier transmits to every descendant in each of its blocks in one hop. A previously reported descendant has already received a proposal for an equally early or earlier time. Induction on $t$ therefore proves the exact arrival rule. Reverse all directions for incoming searches.

\para{Proof of \lemref{lem:metric}}

The last frontier is never expanded. Each answer of a block search is therefore reached in the corresponding graph search by the next time or earlier. The same bound on $h$ applies to the block, and each vertex occurrence contributes at most one submission per search. Apply \lemref{lem:incremental} and sum over blocks. Initialization is parallel, and grouping frontier entries by block and search implements a stage with the stated span.

For independence, first fix the represented graph, the search requests, releases and radii. Exact distances determine every frontier and hence, in canonical vertex order, every submission. These data make no use of the private permutations. Later adaptive requests will depend only on exact counts or sets. We analyze the ideal sequence with fresh permutations at a new stage, and couple the implementation to it until the first failed check or exceeded limit. The same argument applies on restricted bases, initialized with the current parameters.
\hfill$\square$

\section{Reachability in subsets of a block}\label{sec:static}

We prove \lemref{lem:static}. Put $T=L^2$. A query with $x<T$ vertices can use the explicit ordered algorithm from \secref{sec:ordered}, since $\sqrt x\le L$. A larger query can afford extra work proportional to $RT$. We first explain how preprocessing the entire block makes this second choice possible.

Our goal is to cover vertices by chains. Each chain can be represented by its first reachable position. The cost of the reduction depends both on the number of chains and on the number of uncovered vertices that a path can visit.

\subsection{Chains and integer labels}\label{sec:chains}

A chain of a DAG $D$ is a list of distinct vertices $v_1\order\cdots\order v_k$ with $v_i\To_D v_{i+1}$ for each $i<k$. In particular, a chain need not induce a path. We use the following consequence of the flow formulation of chain coverage~\cite{KP24,CGJT}.

\begin{lemma}\label{lem:chains}
Let $D$ have $u$ vertices and $e$ edges and let $1\le \ell\le u$ be an integer. Each vertex $v$ can be given two integer labels $\pi(v^-),\pi(v^+)\in[0,\ell]$ such that
\[
      \pi(v^+)-\pi(v^-)\in\{0,1\},\qquad
      \pi(a^+)\le\pi(v^-)\quad\text{for every }(a,v)\in E(D).
\]
The vertices with equal labels admit a partition into at most $u/\ell$ chains. Every path contains at most $\ell$ vertices with unequal labels. The labels and the chains can be computed in $\soft(u+e)$ sequential time with high probability.
\end{lemma}
\begin{proof}
Split each $v$ into $v^-,v^+$ and add two parallel edges from $v^-$ to $v^+$. One has unit capacity and cost $-1$. All other edges in the network have capacity $u+1$ and cost zero, except for a return edge of cost $\ell$ with that same capacity. For every $(a,v)\in E(D)$ include $(a^+,v^-)$. Add a source $r$, a sink $t$, edges $(r,v^-)$ and $(v^+,t)$ for each $v$, and the return edge $(t,r)$.

Take an integral minimum-cost circulation with zero demands. If $w$ units use the return edge, then $w\ell\le u$ since the zero flow is feasible and the total negative cost is at least $-u$. Removing the return edge leaves an acyclic network, so the remaining flow decomposes into $w$ unit paths. No edge of capacity $u+1$ is saturated.

Mark each vertex crossed by positive flow. Give weight zero to marked vertices and weight one to all other vertices. Every path in $D$ has weight at most $\ell$. Otherwise augment by a unit along the path and the return edge, using the negative-cost edge at every unmarked vertex and the zero-cost edge elsewhere. This would strictly decrease the cost. Compute $\pi(v^-)$ as the maximum of zero and the exit labels of the predecessors of $v$, and $\pi(v^+)$ as that maximum plus the weight of $v$. These are longest-path values in the weighted DAG. They satisfy the required inequalities. Assign each marked vertex to one unit path crossing it. Vertices assigned to the same unit form a chain.

\para{Running time}
The network has $2u+2$ vertices and $O(u+e)$ edges. Its capacities, absolute costs and absolute demands are bounded by $u+1$. Wice~\cite[Theorem~7.1]{Wice} gives an integral minimum-cost flow on such a multigraph in $\soft(u+e)$ expected sequential time. Run independent copies, each stopped after a sufficiently large constant times this bound. Check integrality, capacities, conservation, $w\ell\le u$ and the maximum path weight, the latter by a topological scan. These tests suffice for the construction above. Markov's inequality and $O(\log n)$ copies give the claimed probability.

The paths may have large total length with multiplicity. Number the units from $1$ to $w$ and represent sequences of unit identifiers in balanced trees supporting split and concatenation. In topological order, concatenate the incoming sequences at a node, split the result according to the outgoing flow values, and pass each part on its corresponding edge. At a marked vertex assign it the first identifier of a nonempty part crossing from $v^-$ to $v^+$. Each identifier follows a path by conservation. This uses $O(u+e)$ tree operations of logarithmic cost and outputs at most one assignment per vertex.
\end{proof}

\subsection{Temporal reachability}\label{sec:temporalmodel}

A temporal graph has $w$ vertices and a sequence of events. A vertex becomes active at its first arrival and remains active thereafter. A seed event can activate a specified vertex at its event time. A temporal edge $(x,d,y,a)$, with $d\le a$, activates $y$ at time $a$ if $x$ was active \emph{strictly before} departure $d$. Waiting is free. A query at a given position asks whether a specified vertex is active by that position. We order the event positions distinctly, allowing the two ends of an instantaneous edge to occupy one position. Thus even in this case its own arrival cannot enable its departure. An unreachable vertex has arrival time $\infty$.

The sequence consists of $b\ge 1$ successive layers. Besides the temporal edges within a layer, we allow seeds conditioned on answers in earlier layers. For example, an edge whose endpoints are in different layers can be represented by a query at departure and a conditional seed at arrival. We also allow an OR of specified earlier answers and input bits at the beginning of a layer, with uses from then on. Its input list is reduced once and the result is stored. We charge one record per event or use and one per input to a reduction, including possible seeds independently of their values. Write $N_0$ for the total number of records.

\begin{lemma}\label{lem:temporal}
Given such a temporal graph and an integer $s\ge 2$, all first arrival times and all query answers can be computed with high probability in
\begin{equation}\label{eq:temporal}
        \soft\big(N_0+w+(b+s+w/s)s^{10}\big)\ \text{work}
               \quad\text{and}\quad
        \soft(b+s+w/s)\ \text{span}.
\end{equation}
The bound allows arbitrary delays and arbitrarily many temporal edges with the same ordered pair of endpoints.
\end{lemma}

We prove \lemref{lem:temporal} in \secref{sec:temporal}. We first specify the instance used here.

\para{Reduction}
Fix the chains of \lemref{lem:chains}. Let $D^+$ contain $D$ and every forward pair on each chain. Given a subset $X$, keep the original edges inside $X$ and the subsequence of each chain belonging to $X$. Make one temporal vertex for each nonempty subsequence. Process labels $0,\ldots,\ell$ as layers. Within a layer, use the topological order of $D$.

At a marked vertex $v$ with common label $j$, place incoming arrivals and its possible seed before a query of its chain, and outgoing departures after that query, all in layer $j$. An edge between two marked vertices of the same label gives a temporal edge. If the edge advances to a later layer, it supplies a conditional seed there using the answer at the tail. At an unmarked vertex $v$, take the OR of the seed bit and all incoming reachability bits. This reduction is placed at the beginning of layer $\pi(v^+)=\pi(v^-)+1$, so every input is available. Its outgoing edges use the resulting bit. In particular, an edge from an unmarked vertex to a marked vertex gives a conditional seed, and an edge between unmarked vertices gives an input to a later OR. Each use of a bit stores a pointer to its source.

The answer at each vertex is exactly its reachability bit in $D^+[X]$. Indeed, waiting on a chain implements all its forward pairs. A temporal edge or a true input to an OR transmits along an original edge or from a seed. Conversely every seed, original edge and consecutive pair of surviving chain vertices transmits its bit in the specified order. Induction on layer and topological order proves equality. This uses $O(|X|+|E(D[X])|)$ records. Reversing the order and the chains, exchanging the two labels and replacing each by its complement in $\ell$ gives exactly the reverse of $D^+$.

For example, in \figref{fig:chains} let $X$ omit $a_2$ and contain all other vertices. Starting at $a_1$, waiting on the first chain reaches $a_3$ despite the omission. The temporal edge from $a_1$ to $b_2$ activates the second chain. The input from $b_2$ then suffices for the OR at $c$. This computation is valid for a subset query on the original block. A new block induced on $X$ would require its own preprocessing.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[>=Stealth, every node/.style={font=\small},
 member/.style={circle,inner sep=0pt,minimum size=6.8mm,draw=black,fill=black!15},
 outside/.style={circle,inner sep=0pt,minimum size=6.8mm,draw=black}]
\foreach \i in {1,2,3,4}{
 \node[member] (a\i) at (1.55*\i,1.05) {$a_{\i}$};
 \node[member] (b\i) at (1.55*\i,-1.05) {$b_{\i}$};}
\node[outside] (c) at (4.65,0) {$c$};
\node[outside] (d) at (6.2,0) {$d$};
\foreach \v/\w in {a1/a2,a2/a3,a3/a4,b1/b2,b2/b3,b3/b4}
 \draw[->,thick,black!85] (\v)--(\w);
\foreach \v/\w in {a1/b2,a2/c,b2/c,c/d} \draw[->,semithick,black] (\v)--(\w);
\node[anchor=west,inner sep=0pt] at (7.1,0) {%
 \renewcommand{\arraystretch}{1.14}%
 \begin{tabular}{@{}lcc@{}}\toprule
 Vertex $v$ & $\pi(v^-)$ & $\pi(v^+)$\\\midrule
 $a_i,b_i$ & 0 & 0\\
 $c$ & 0 & 1\\
 $d$ & 1 & 2\\\bottomrule
 \end{tabular}};
\end{tikzpicture}
\caption{Reduction to two temporal vertices for $\ell=2$. The shaded chains each carry one unit of flow. The edge $(a_1,b_2)$ is a temporal edge in layer zero. Vertices $c$ and $d$ receive their reachability bits at the beginnings of layers one and two, respectively.}
\label{fig:chains}
\end{figure}

\subsection{Answering a subset query}

If $u<T$, set $D^+=D$. Otherwise compute the chains of \lemref{lem:chains} with $\ell=L$ and use their augmentation $D^+$. This takes $\soft(Ru)$ work and span once. For each query scan the incident lists of the vertices in $X$ using a dictionary for membership, then sort the participating chain members by chain and position. This takes $\soft(Rx)$ work and polylogarithmic span. Use one of the following two computations.

\para{Fewer than $L^2$ vertices}
Add just the consecutive surviving pairs of each chain. The resulting ordered graph has $O(Rx)$ edges, including at most $x$ new edges, and the same reachability as $D^+[X]$. The explicit algorithm in \secref{sec:ordered} uses $\soft(Rx)$ work and $(1+\sqrt x)n^{o(1)}\le 2Ln^{o(1)}$ span. This covers all queries on a block with $u<T$.

\para{At least $L^2$ vertices}
Use \lemref{lem:temporal} on the restricted chains. We have $N_0=O(Rx)$, $w\le x$, $b\le L+1$, $s\le L$ and
\[
                \frac ws\le \frac{u}{Ls}=\soft(L),
                 \qquad\text{since } u=\soft(sL^2).
\]
Thus the span is $\soft(L)$. The extra work is $\soft(Ls^{10})$, and the choice of $L$ in \tabref{tab:parameters} gives
\begin{equation}\label{eq:afford}
                     Ls^{10}\le \sqrt R\,L^2\le R L^2\le Rx.
\end{equation}
This is why an additive cost in the temporal algorithm can be paid separately on every large query.

Both procedures compute reachability in the same $D^+[X]$. The base edges give the first inclusion in~\eqn{eq:sandwich}, and the witnesses of the chain pairs give the second. Reversing the construction proves the claim for backward queries. Fresh choices after fixing each query give the required probability bound. This proves \lemref{lem:static}.

\section{A parallel algorithm for temporal reachability}\label{sec:temporal}

We prove \lemref{lem:temporal}. A chronological scan is easy. At each departure we test whether its tail has already been activated and use the answer at the corresponding arrival. The difficulty is that this scan can take one sequential step per edge. Instead we count only events at which a vertex is activated \emph{for the first time}. There are at most $w$ such events.

\subsection{Dividing the event sequence}\label{sec:timescales}

Set $K=s^2$. We use the same rule at two scales. Try to solve an interval assuming a bound on the number of first arrivals in it. On failure bisect it by event index, solve the left half and then solve the right half using the left half's answers. A singleton can always be evaluated directly. At any one depth of bisection the intervals are disjoint. If each failed interval has more than $k$ first arrivals, there are at most $w/k$ failures at that depth.

For instance, an interval containing $10^6$ edges between the same two vertices can have at most two first arrivals. This is why we divide according to first arrivals, while using the event order to locate the halves.

At the outer scale we call an interval an \emph{epoch} and use the bound $K$. Within an epoch, its intersections with the successive layers are called fragments. We prepare all fragments concurrently before the input bits of later layers are known. This takes $\soft(s)$ span. Then we solve the fragments in order. At the inner scale we bisect each fragment into \emph{windows} using the bound $s$. Each window test will take polylogarithmic span. The reason for the two scales is simple. There is room for $K/s=s$ groups of $s$ first arrivals in a small epoch. The resulting tests cost only $\soft(s)$ span in addition to the time for one test per fragment.

Call an epoch small if at most $K$ vertices first activate in it. We prove two properties. In a small epoch every window with at most $s$ new activations succeeds with high probability, and every accepted window is exact on the same event. For all epochs, even those exceeding the bound, an independent check of the original records is required before any answer becomes permanent. \secref{sec:epoch} combines the costs of successful and failed attempts.

\subsection{Preparing the fragments}\label{sec:thresholds}

Fix a fragment of $p$ records. Temporarily remove vertices already active before the epoch. The effects of such vertices can be supplied directly as seeds. For the preparation consider just the temporal edges between remaining vertices whose departures and arrivals both belong to the fragment. An edge departing earlier gives a seed with a condition determined by the earlier history. We use sparse arrays indexed by the vertices participating in this fragment.

\para{Truncating the sets of destinations}
A state $(x,t)$ means that $x$ is active by position $t$ and permits departures strictly after $t$. List all possible seed and arrival positions for each vertex and the fragment boundaries, retaining these even when edges are subsequently deleted. Let $D_s(x,t)$ be the set of vertices attainable from this state using at most $s$ internal edges, counting $x$. For each participating vertex choose a listed threshold $\tau_x$ satisfying
\begin{equation}\label{eq:threshold}
 |D_s(x,t)|\le K\ \Longrightarrow\ t\ge\tau_x,
            \qquad |D_s(x,\tau_x)|\le 4K.
\end{equation}
Independently sample each vertex with probability $1/K$. A set of size at most $K$ is hit with probability at most $3/4$ since $K\ge 4$, and a set of size greater than $4K$ is hit with probability at least $1-e^{-4}$. Repeat independently $C_1\log(2n)$ times and choose the earliest listed position whose empirical hit rate is at most $7/8$. The final position qualifies with high probability. Concentration and a union bound over all listed states give~\eqn{eq:threshold}. If no position qualifies, the attempt fails.

For a single sample set, initialize latest feasible times to the fragment end at sampled vertices and to $-\infty$ elsewhere. In each of $s$ reverse rounds keep the previous values and take the maximum at $x$ of all proposals $d-1$ from $(x,d,y,a)$ for which $a$ is at most the previous value at $y$. We use integer positions, writing $d^-=d-1$. Induction on the number of edges proves the recurrence. Since bounds only increase, each edge need make its proposal only once, when it first becomes eligible. Store incoming edges sorted by arrival time. When a bound changes, find the newly eligible interval by binary search and reduce proposals by tail. Each changed bound after initialization is attributable to a new proposal. The work for all tests is $\soft(p+s)$ and the span is $\soft(s)$.

Discard internal edges with $d\le\tau_x$ or $a<\tau_y$. Call the remaining edges $E'$. From $(x,\tau_x)$ at most $4K$ vertices are attainable within $s$ edges of $E'$, so $x$ has at most $4K$ distinct out-neighbors. For each ordered pair store lists giving the earliest arrival after a specified start and the latest departure for a given arrival deadline. Suffix minima in departure order and prefix maxima in arrival order suffice. A segment tree of maximum departures in arrival order also finds the first arrival in a specified interval whose departure exceeds a given time. Each such lookup takes logarithmic work and span.

\begin{claim}\label{clm:trim}
In a small epoch satisfying~\eqn{eq:threshold}, the deletions preserve every usable internal edge between the remaining vertices.
\end{claim}
\begin{proof}
If a remaining vertex $x$ is truly active by a listed position $t$ in the fragment, all vertices of $D_s(x,t)$ become active by the end of the epoch. All were inactive at its start. Thus $|D_s(x,t)|\le K$, and $t\ge\tau_x$. Apply this first to the activation time of the tail, or to the fragment entrance if already active there. A usable departure is strictly later. Apply it again to the head at the arrival position, even if that head was active earlier. Both tests pass.
\end{proof}

\subsection{Grouping temporal edges by random minima}\label{sec:groups}

The edges of a path realizing first arrivals have to be found without scanning the entire fragment for each window. We would like to put many consecutive edges of that path in the same small group. The following rule uses the same fact about nested sets as the incremental search.

After the thresholds have been fixed, permute the participating vertices uniformly and independently. Treat each vertex $u$ as a possible origin at time $\tau_u$. For $t\ge\tau_x$ let
\[
 A_j(x,t)=\{u:\text{$(u,\tau_u)$ can reach $x$ by $t$ using at most $j$ edges of $E'$}\}.
\]
Each set contains $x$. Write $f_j(x,t)=\arg\min_{u\in A_j(x,t)}\rank(u)$. Add the cut $d^-$ immediately before every retained departure to the state list of its tail. We store the distinct values of $f_j$ for $0\le j\le s$ at every eligible listed state. Define a group $E_u$ by a single rule for all edges,
\begin{equation}\label{eq:group}
  (x,d,y,a)\in E_u
  \quad\Longleftrightarrow\quad
  f_j(x,d^-)=u\quad\text{for some }0\le j<s,
                    \qquad (x,d,y,a)\in E'.
\end{equation}
Store at most one copy per distinct group.

\begin{claim}\label{clm:groups}
Each $E_u$ involves at most $4K$ vertices. With high probability all groups and lists of minima can be built in $\soft(p+s)$ work and $\soft(s)$ span and have $\soft(p)$ total size. For any polynomial number of fixed temporal paths of at most $s$ edges of $E'$ starting at eligible listed states, the following holds simultaneously with high probability. Removing $O(\log n)$ individual edges from each path leaves $O(\log n)$ contiguous subpaths, each in a group listed at its starting state.
\end{claim}
\begin{proof}
An edge in $E_u$ has its tail reachable from $(u,\tau_u)$ before departure in at most $s-1$ edges, hence its head is reachable in at most $s$ edges. Apply~\eqn{eq:threshold}. For each state the sets $A_j$ are nested as $j$ grows, so \lemref{lem:records} bounds the number of stored minima.

To construct them, begin with $f_0(x,t)=x$. At each step keep the old minimum and let each edge propose the old minimum at its departure cut to the suffix of the head's states beginning at arrival. Take minima in permutation order. The last edge of a path gives precisely this recurrence. After the first step only cuts changed in the preceding step need to make proposals. All other proposals have already been considered and ranks can only decrease.

For fixed $j$, ranks on one vertex are nonincreasing in time. Sort the new suffix proposals by their first position and take prefix minima to obtain disjoint intervals of constant proposed rank. In each interval binary search for the prefix whose old rank is strictly larger. Read the old array before writing all changed entries in parallel. Index each cut by the departures that use it. Apart from a polylogarithmic cost per round, the work is near-linear in the proposals and changed entries. Each departure has one cut, and each cut changes only logarithmically often with high probability. This proves the construction bound.

For the path assertion write $(x_i,t_i)$ for the starting state and successive arrivals, and $d_i$ for the next departure from $x_i$. At step $i$,
\begin{equation}\label{eq:pathsets}
          A_i(x_i,t_i)\subseteq A_i(x_i,d_i^-)
                             \subseteq A_{i+1}(x_{i+1},t_{i+1}).
\end{equation}
The first inclusion follows by waiting and the second by taking the edge. Whenever the same minimum occurs at two consecutive arrival states it also occurs at the intermediate departure cut. The edge therefore belongs to its group by~\eqn{eq:group}. Apply \lemref{lem:records} to~\eqn{eq:pathsets}.
\end{proof}

We use the last assertion only for paths obtained by following the first causes of actual activations, with deterministic tie breaking and true preceding histories. Conditional on the thresholds, the paths for all choices of window and target are fixed independently of the permutation. There are polynomially many such choices.

\subsection{Selecting short lists of incoming edges}\label{sec:deadlines}

A group contains few vertices, but two of them may be joined by arbitrarily many temporal edges. We use a list of deadlines to locate a short interval of possible first arrivals.

For each group $E_u$, sort the incoming edges at each head by arrival. Set
\[
                                  q=sK^2=s^5 .
\]
At every $q$th arrival on a list, store a table of the latest feasible start at every vertex of the group for reaching this head by this deadline using at most $s$ group edges. To compute a table, use the reverse recurrence of \secref{sec:thresholds} with just the specified head initialized at the deadline. In each round make one latest-departure query for each nonempty ordered pair. There are $O(K^2)$ such pairs per group. Hence one table takes $\soft(sK^2)=\soft(q)$ work and $\soft(s)$ span. Charge it to the preceding $q$ copies including this deadline. The charges are disjoint. All tables are computed concurrently. Store only nonempty pair lists, so even a group having no table costs near-linear work in its copies.

Given one starting state and group, binary search the deadlines for each head to find the first feasible one. Each test compares the start to a table entry and is monotone in the deadline. Select the at most $q$ arrivals after the preceding deadline up to and including the first feasible one. If no deadline is feasible, take the final incomplete list. If the earliest arrival within $s$ group edges is achieved by an edge, an attaining edge lies in the selected list. A zero-edge start is handled separately. Unreachable heads can contribute a superfluous list. The work per starting state and group is $\soft(1+Kq)$ with polylogarithmic span.

For example, let $s=2$, so $q=32$. For a list of $90$ arrivals we store two tables, at positions $32$ and $64$. If the first deadline is infeasible and the second is feasible, we read entries $33$ through $64$. We need no table for the last $26$ entries.

\subsection{Testing one window}\label{sec:window}

Once the preceding fragments are solved, scan this fragment once to evaluate all conditional inputs, including the effects of vertices active at its entrance. For a departure in the past, check activity at the departure. Retain the earliest external seed on each remaining vertex. More than $K$ such vertices imply that the epoch can be rejected. We extend a committed prefix of the current fragment, using the following test for a window immediately after it.

Exclude vertices already active at the beginning of the window. For each remaining vertex use the earliest external seed in the window, if any. An earlier external seed would have activated the vertex already. Edges from excluded vertices give additional seeds at arrival whenever the tail was active before departure, even when departure preceded the window. For vertices active at fragment entrance these effects were included in the initial scan. For at most $K$ vertices newly active in the committed prefix we use at most $4K$ pair lists apiece, querying by arrival interval and actual first time. Thus $\soft(K^2)$ work suffices for the seed computation. Retain only the earliest seed per head. In a small epoch \clmref{clm:trim} justifies using $E'$ for this step.

\para{One search on the union}
A label at $x$ is the time of an actual route from a window seed, with $\infty$ meaning that there is no label. Labels can only improve, that is, decrease. In each round we put all edges selected from the current labels into one graph $H$. An edge selected from one start can be used by any other start that reaches its tail in time. This is sound because every selected edge is an original temporal edge. The ability to mix the lists lets us apply a single limit of $s$ destinations to the entire search.

\begin{procedure}{alg:window}{Testing a window for at most $s$ new activations}
\begin{steps}
\item Initialize each label to the earliest seed at that vertex. Reject if more than $s$ labels are finite.
\item Repeat for $C_2\log(2n)$ rounds, or stop at closure. Start each round with an empty $H$. In parallel for every finite label $(x,t)$ do the following.
\begin{substeps}
\item For each out-neighbor of $x$ in $E'$, add the edge with earliest arrival in the window among those departing after $t$, if one exists.
\item For each group listed at $(x,t)$, use \secref{sec:deadlines} to select the short lists in the full group. Add their union to $H$.
\end{substeps}
Discard edges outside the window or with an excluded endpoint. Compute earliest arrivals in $H$ from all current labels by \clmref{clm:double}. Keep the resulting labels, including zero-edge routes. Reject on overflow.
\item Accept only if all window seeds are covered and one more relaxation on $E'$ within the window would leave the labels unchanged.
\end{steps}
\noindent A required state below its threshold or an exceeded test budget rejects only this window. No change is committed by a rejected test.
\end{procedure}

A group with no useful edges can be skipped. The direct edges in step 2(a) allow us to move between two consecutive portions of a path with different minima. In step 2(b) the deadline lookup precedes the filtering. This order matters because the tables were built for the entire group. The closure test in step 3 uses the same pair lookups as step 2(a). It compares the earliest proposed arrival at each head with its label, treating missing labels as infinity.

\begin{claim}\label{clm:double}
Given a list $H$ of temporal edges and at most $s$ initial labels, we can compute all earliest arrivals from these labels, or certify that more than $s$ vertices are reached, using
\[
                         \soft\big((|H|+s)s^2\big)
                    \quad\text{work and polylogarithmic span}.
\]
\end{claim}
\begin{proof}
Make one state for each initial label and one for each arrival of an edge in $H$. There are at most $|H|+s$ states. At a state $(x,t)$ store a row with the earliest attainable time for each destination, starting at $x$ at time $t$, under a common edge budget. Include $(x,t)$ itself. A row with more than $s$ distinct destinations is replaced by the symbol $\top$.

For one edge, sort the edges leaving each vertex in departure order. A suffix reduction gives the minimum arrival for each head among departures strictly after the starting time. Merge lists by taking minima per head and writing $\top$ when there are too many heads. This operation is associative, with $\top$ absorbing, because adding entries cannot reduce the number of distinct destinations.

To double the edge budget, replace each entry $(y,a)$ by the old row starting at $(y,a)$, then merge the rows. Every such entry is a state. An earlier arrival at $y$ can wait and take any edge available after a later arrival. Thus the earliest entry suffices for all routes that split at $y$. Moreover, if a substituted row is $\top$, all its destinations are actually attainable from the starting state, which therefore also overflows. Rows already equal to $\top$ stay so. This proves the row invariant by induction.

After doubling to the number of states, every possible route is covered, since time strictly increases from one visited state to the next. Merge just the rows of the initial labels. Only an overflow in this final union forces rejection. For example, a vertex outside the reached set may have many outgoing edges without affecting the answer. Each row substitutes at most $s$ lists of size at most $s$. Sorting and segmented minima give the stated work and span, including the suffix reductions.
\end{proof}

\para{Work of a test}
Each of at most $s$ finite labels uses at most $4K$ direct edges and $O(\log n)$ groups with high probability. Each group contributes at most $q$ edges per head for at most $4K$ heads. Since $K=s^2$ and $q=s^5$, the two relevant bounds are
\begin{equation}\label{eq:testwork}
                 |H|=\soft(sKq)=\soft(s^8),\qquad
                 \soft\big((|H|+s)s^2\big)=\soft(s^{10}).
\end{equation}
Seed formation, selection, filtering, checking and logarithmically many rounds fit the same work bound. All these operations have polylogarithmic span. Impose those limits even for tests with more than $s$ true first arrivals.

\subsection{Why the selected edges suffice}\label{sec:correctwindow}

Fix a small epoch and a window following an exact prefix. Assume the threshold and permutation events above. Every finite label has a witness because the initial labels are true seeds and the edges in $H$ are real. If the test accepts, the final labels are closed under all usable edges of $E'$ in the window. By \clmref{clm:trim} no usable internal edge has been lost. Chronological induction gives exactness. In particular a window with more than $s$ true first arrivals cannot be accepted.

Conversely suppose that at most $s$ vertices first activate in this window. Starting at any of them, trace the edge responsible for its first arrival backwards to a window seed. Each step goes to a strictly earlier first arrival. In forward order this gives a path of at most $s$ edges on which every arrival is the true first arrival at its vertex. We use this property of the path twice.

\begin{enumerate}
\item \emph{Selection.} By \clmref{clm:groups}, the path consists of $O(\log n)$ subpaths in single groups, separated by $O(\log n)$ individual edges. Suppose the start of a subpath has its true label. Its group occurs in the stored list there. Every later vertex of the subpath is reachable at its true first time from that start in at most $s$ group edges. No route in the full group, even through a vertex activated before the window, can arrive earlier. Such a route would be valid in the original chronological computation from the same true start. Thus each of the subpath's arrivals is the earliest attainable under the one budget $s$ in the full group. Since arrival positions are distinct, its edge is in the list chosen at that head. The subpath itself stays in the window and avoids excluded vertices, so all its edges survive filtering.
\item \emph{Propagation.} \clmref{clm:double} follows all those edges in one round. An individual edge between subpaths is covered by the direct lookup in step 2(a), since it too gives a first arrival. A true label cannot subsequently improve. A reachable overflow is impossible, since every vertex reached in the union is truly active in the window and there are at most $s$ such vertices.
\end{enumerate}

Induction along the subpaths and the individual edges proves that $O(\log n)$ rounds suffice for every target. The path choices use the true first arrivals, independently of the grouping permutation. This proves the claimed window guarantees.

\subsection{Checking epochs and summing the costs}\label{sec:epoch}

Within a fragment, try the full interval first. Bisect a rejected window, processing its left half before its right half. In a small epoch, a fragment containing $a$ new activations has at most $a/s$ rejected windows at any one depth. The resulting binary tree has $\soft(1+a/s)$ nodes. A singleton can be handled directly, testing a delayed edge at its actual departure. Once the fragment is complete, scans give the query answers and the bits for later fragments.

A small epoch with $N'$ records and $b'$ fragments has $\sum a\le K=s^2$. The preparations run concurrently. Using~\eqn{eq:testwork}, its total cost with high probability is therefore
\begin{equation}\label{eq:epoch}
          \soft\big(N'+(b'+s)s^{10}\big)\ \text{work},
                         \qquad \soft(b'+s)\ \text{span}.
\end{equation}
Apply these limits to every attempt, including unsuccessful ones. Store tentative first times and answers in a local dictionary using the committed history as default.

\para{Why a separate check is needed}
For $s=2$, seed $x$ at time $1$. Use edges $(x,2,y,3)$ and $(y,4,z,5)$ followed by edges from $z$ to $17$ distinct leaves. From $(x,1)$ only three vertices are attainable in two edges. From $(y,3)$ there are $19>4K$. On~\eqn{eq:threshold} the edge arriving at $y$ is discarded. A check on retained edges alone could accept just $x$. In such a large epoch the original records are indispensable.

Before accepting any epoch check that at most $K$ vertices are newly activated. Verify the seed conditions, stored queries and OR results against all original records. Every finite new time must be witnessed at that time by a true seed or an edge whose tail was active strictly before departure. Every true seed and every usable edge must have its destination active by arrival. These checks prove exactness by chronological induction, regardless of the random choices. They take $\soft(N'+1)$ work and polylogarithmic span, including committing or discarding the tentative changes.

\para{Total cost}
Bisect a failed epoch as in \secref{sec:timescales}. An OR is one indivisible event of weight one plus its number of inputs. Uses are separate records pointing to its saved result. For an edge crossing a split, use the saved activity at departure to determine the seed at arrival. Thus no input list has to be copied for each use, and each record is charged at most a constant number of times at one depth.

With high probability only epochs containing more than $K$ true first arrivals split. There are at most $w/K$ such splits at one depth, hence $\soft(1+w/K)$ attempts overall. At a depth the number of layer fragments is at most the number of layers plus the number of interval boundaries. This gives $\soft(b+w/K)$ fragments in total. The span in~\eqn{eq:epoch} sums to
\[
          \soft\big(b+w/K+s(1+w/K)\big)=\soft(b+s+w/s).
\]
For work, multiply this expression by $s^{10}$ and add $\soft(N_0+w)$ for scanning records and maintaining the one shared array of committed first times. This proves \lemref{lem:temporal}.

\section{Proof of the main theorem}\label{sec:final}

We analyze \algref{alg:overall} first on the event that the randomized constructions succeed.

\para{Work}
At each stage there are $\soft(n)$ vertices, block vertex occurrences, and releases, and $\soft(nR)$ stored edges. The overlap is polylogarithmic with high probability (Appendices~\ref{sec:pivots} and~\ref{sec:partition}). Thus \lemref{lem:metric} gives $\soft(nR)$ work per stage. This also covers the remaining operations of Lemmas~\ref{lem:orderedpass} and~\ref{lem:partition}, including the explicit closures by~\eqn{eq:cubic}. We have a constant number of passes, polylogarithmically many stages per pass, and one final search. Since $nR=O(m_0+1)$, the total work including input reduction is $\soft(m_0+1)$.

\para{Span}
The search radii are $\soft(P)$ in the decomposition, $O(\beta)$ in the ordered construction, and $P$ in the final search. The explicit case takes $\soft(P)$ span. In the implicit case, concurrent preprocessing of all blocks in a stage takes $\soft(RB)$ span, with $RB=O(s^{21})$ by \tabref{tab:parameters}. In either case, by~\eqn{eq:basic} and~\eqn{eq:metric},
\[
     S \le \soft(s^{21})+PL\,n^{o(1)}
       \le n^{21/43+0.0015+o(1)}
        = O(n^{0.49}).
\]
Here $21/43+0.0015<0.49$. Since $n\le n_0$, \appref{sec:implementation} gives the claimed bound in terms of $n_0$.

\subsection{Verification and the work bound}\label{sec:verification}

\para{Exactness}
Every explicit shortcut has a witnessing path. Whenever a pivot requires its full ancestor or descendant set, check that the reported set contains the pivot and is closed in the required direction under the explicit edges and the base edges of every block. This implies closure under the implicit edges. Scanning only the lists of reached vertices preserves the work bound by the same overlap argument. Check seed inclusion and closure likewise after every explicit subset search.

In the implicit case, the tests of \lemref{lem:chains} certify the chains and labels. \secref{sec:epoch} verifies temporal answers against the original records. Thus every completed subset query is exact. Run each incremental batch until no messages remain or the work limit is reached. Given exact subset answers, the updates in \secref{sec:repair} are deterministic. Hence a completed search reports true distances through its prescribed radius.

Partition estimates cannot create a false path between centers, and we check the size reductions. By the projection argument of \secref{sec:passes}, every reported vertex is reachable. Conversely, we check that the output contains $s_0$ and is closed under the original edges. Induction along any original path excludes omissions.

\para{Probability of fast completion}
Draw fresh randomness after fixing each new input. For a shared permutation, analyze the whole sequence of ideal exact answers as in Sections~\ref{sec:incremental} and~\ref{sec:groups}, without conditioning on earlier running times. Couple the bounded execution to the unrestricted one until a global check fails or a limit is exceeded. There are polynomially many calls before the work limit. A union bound over these calls and the rounding errors in \appref{sec:budget} gives the required probability. The costs include rejected windows and epochs.

\para{Worst-case work}
Limit the algorithm to $C_7(m_0+1)\log^{C_8}(2n_0)$ operations for sufficiently large constants $C_7,C_8$. Enforcing this limit incurs polylogarithmic overhead (\appref{sec:budget}). On global failure or budget exhaustion, ordinary search on the compacted graph returns the exact answer in $O(m_0+1)$ additional work. Thus the work bound holds on every execution and the span bound holds with high probability. This proves \thmref{thm:main}.\hfill$\square$

\clearpage
\begingroup
\small
\setlength{\emergencystretch}{2em}
\pdfbookmark[1]{References}{references}

\endgroup

\clearpage

\appendix

\section{Statement on the Use of AI}\label{sec:ai-use}
ChatGPT Astra 6.3 was used to assist with algorithm exploration, analysis, proof checking, and drafting and editing of the exposition. Codex was used separately to assist with drafting the mathematical exposition and checking references.

\section{Shortcutting an ordered DAG}\label{sec:pivots}

We prove \lemref{lem:orderedpass}. Let $Q$ have $N$ vertices and $M$ edges in a supplied topological order. Throughout a construction $N$ refers to the full input, even when processing a small interval. The proof follows the pivot analysis of~\cite{JLS,ABGS}. We include it to account for the overlap, the restrictions of the stored blocks and the explicit scale-one case used in \secref{sec:ordered}.

\subsection{The construction}

Use a balanced binary tree of intervals of the order. Singletons require no shortcuts. Merge the children of each interval, in parallel for intervals at the same height. The input to a merge consists of the two augmented children and all original edges crossing between them. Freeze this graph throughout the merge. If both children have diameter at most $\beta$, each reachable pair in the parent has distance at most $2\beta+1$, since a path uses at most one crossing edge. All shortcuts added in the merge are available to subsequent merges.

\begin{procedure}{alg:pivot}{One repetition on a merged interval $A$}
\begin{steps}
\item Start with the single piece $A$. Put $k=\max\{2,\ceil{\log^2(2n)}\}$.
\item For $i=0,1,\ldots$ put $p_i=\min\{1,C_0 k^{i+1}\log(2n)/N\}$, with $C_0$ a sufficiently large constant. In parallel in each remaining piece $X$ do the following.
\begin{substeps}
\item Sample each vertex independently with probability $p_i$. For each sampled pivot $p$, search forwards and backwards in the frozen graph restricted to $X$, to radius $2\beta+1$.
\item Add edges from all ancestors to $p$ and from $p$ to all descendants, omitting loops. If $p_i>1/B$ or $p_i=1$, also store the two blocks induced in $Q$ by these search sets.
\item Partition $X$ by the two reachability bits for every sampled pivot. Retain each class containing no pivot as a piece for the next level.
\end{substeps}
\item Stop after the first level with $p_i=1$. Return all additions.
\end{steps}
\end{procedure}

The merge takes the union of $O(\log n)$ independent repetitions of \algref{alg:pivot}. We analyze one repetition conditional on the hopbound for both children.

\para{Convexity and correctness}
Along a path, reachability from a fixed pivot is nondecreasing, and reachability to that pivot is nonincreasing. Every class is therefore convex, and a class containing a pivot consists only of the pivot. Inductively the pieces are convex in the frozen graph. All shortest paths between vertices in a piece remain there, including the base paths witnessing any block edges on them. Consequently a bounded search finds the full search set. This also proves convexity in the original graph and equality of reachability in the piece with that in the corresponding subgraph of $Q$. Each search set is itself convex in the piece. Thus every comparable pair in a stored block acquires a one-hop path, and every addition preserves reachability.

\para{Number and size of searches}
At the start of level $i$, with high probability every vertex has at most $\ceil{N/k^i}$ ancestors and as many descendants in its piece. Indeed, conditional on the current pieces, consider the last $\ceil{N/k^{i+1}}$ ancestors of a vertex in topological order, if there are that many. With high probability some pivot lies in this suffix. It reaches the vertex and cannot reach any earlier ancestor. This separates the vertex from all those earlier ancestors. The reversed argument applies to descendants. Induction and a union bound prove the assertion.

The number of searches in one direction visiting a vertex is the number of sampled vertices in the opposite search set. Its conditional mean on the preceding size bound is $O(k\log n)$, including at the first level with $p_i=1$. Chernoff bounds give a common bound $H=\log^{O(1)}(2n)$ on the sum for any two endpoints in the two directions, with high probability. Call a level \emph{early} if $p_i\le 1/B$ and $p_i<1$, and \emph{late} otherwise. At late levels $N/k^i\le C_0 kB\log(2n)$, so every block has $\soft(B)$ vertices.

\subsection{Analysis of the hopbound}

Fix a path in the original interval between two comparable vertices, before sampling. Follow a consecutive segment $P$ inside a piece. Let $a(P)$ be the number of vertices of the piece that reach its last vertex or are reachable from its first vertex. Following~\cite{JLS,ABGS}, call these vertices relevant to $P$. A vertex satisfying both conditions is a bridge. A sampled bridge gives a path of at most two edges between the endpoints, in which case we give $P$ no children. Otherwise each of the $z$ sampled relevant vertices distinguishes at most a prefix or a suffix of $P$. Thus $P$ splits into at most $z+1$ consecutive segments $P_j$ in distinct child pieces.

\begin{claim}\label{clm:potential}
Conditional on the history before the current level and the number $z$ of sampled relevant vertices,
\[
                \EXP\left[\sum_j a(P_j)\,\middle|\,z\right]
                       \le \frac{2a(P)}{z+1}.
\]
\end{claim}
\begin{proof}
Write $a=a(P)$. A child can count only a previously relevant vertex, and each such vertex belongs to at most one child. For $z=a$ none survives. Otherwise choose a uniform $(z+1)$-subset of relevant vertices and hold out one of them uniformly. The rest form a uniform $z$-sample, and the held-out vertex is uniform among the $a-z$ remaining vertices. Fix also the choices of irrelevant pivots.

At most two choices of the held-out vertex can leave it relevant to a child. If the subset contains a bridge, only a unique bridge held out can succeed. In the absence of bridges consider two candidates $u,v$ reaching the end of $P$. Order them by the first vertex of $P$ that they reach, breaking ties arbitrarily. No vertex of $P$ reaches either candidate. If $u\To v$, then holding out $u$ separates it from all of $P$ by the bit for reaching $v$. Otherwise, holding out $v$ separates it from every vertex of $P$ it reaches, since all those vertices are reached from $u$ while $v$ is not. Thus at most one candidate reaching the end succeeds. Reversal gives at most one reachable from the start. The expected count is at most $2(a-z)/(z+1)$.
\end{proof}

Cauchy--Schwarz and Jensen's inequality give
\[
       \EXP\left[\sum_j\sqrt{a(P_j)}\,\middle|\,z\right]
       \le\sqrt{(z+1)\EXP\left[\sum_j a(P_j)\,\middle|\,z\right]}\le\sqrt{2a(P)}.
\]
The expected sum of the square roots at level $i$ is at most $2^{i/2}\sqrt N$. At an early level, conditional only on the past, the expected truncated number of relevant pivots is at most
\[
                 \EXP[\min\{z,H\}]\le \min\{a(P)/B,H\}
                       \le \sqrt{Ha(P)/B}.
\]
If $J$ is the number of levels, the expected sum of these truncated counts is at most $J2^{J/2}\sqrt{HN/B}$. We have used the unconditional sampling law at each step. We may now apply Markov's inequality and intersect with the high-probability event bounding every $z$ by $H$. With constant probability the same bound, up to a constant factor, holds for the untruncated sum. Each early split contributes at most $z$ cuts, and each segment resolved by a bridge consumes at least one sampled relevant vertex. The number of segments entering late levels is at most one plus the number of cuts.

\para{Late levels}
In the absence of a sampled bridge, take the longest prefix reaching a common sampled pivot and the longest suffix reachable from a common sampled pivot. Either may be empty. Each nonempty portion takes at most one hop in its block. If they intersect, use a vertex of their intersection to join the two hops. Otherwise all intermediate vertices have zero bits for all pivots, so at most one segment continues to the next level. Original edges connect the portions. The last level samples every vertex. Hence each segment entering the late levels costs $O(1+J)$ hops.

A sufficient integer value of $\beta$ is a large constant times
\begin{equation}\label{eq:betascale}
                (1+J)^2 2^{\ceil{J/2}}(1+H)
                       \big(1+\ceil{\sqrt{N/B}}\big).
\end{equation}
Indeed $J=O(1+\log(2N)/\log\log(4n))$, and $N$ is polynomial in $n$. This scale is fixed before all merges. Independent repetitions amplify the constant success probability for a pair, and a union bound over pairs and merges proves the diameter assertion. Any larger radius bound can be used as well.

\subsection{Representation size and cost}

Encode the tuples by lists of nonzero entries with pivot identifiers. Sorting and repeated doubling of equal prefix lengths assign identifiers to equal lists in near-linear work and polylogarithmic span. To restrict an old block in a stage, group its vertices by piece and retain a base edge just when both ends have the same piece identifier. These restrictions are disjoint within the block. To build a new block, scan original adjacency lists of its vertices and test membership of the opposite endpoints. The search count bounds the number of scans per vertex by $O(H)$ at a level. Thus the numbers of new vertex occurrences and explicit edges at a hierarchy depth are $\soft(N)$, and the number of base edges is $\soft(N+M)$. These bounds add over depths because new blocks use only edges of $Q$. Searches process occupied frontiers, so the factor $2^{\ceil{J/2}}$ in~\eqn{eq:betascale} affects only the span. This proves \lemref{lem:orderedpass}.

\section{A directed low-diameter decomposition}\label{sec:partition}

We prove \lemref{lem:partition} for the representation of \secref{sec:pre}. We use the directed ball partition of~\cite{ABC,HJS} (see Appendix~A of the full version of~\cite{HJS}). Recall that $D_0=\ceil{C_3P\log^2(2n)}$. A unit edge $(x,y)$ is preserved if the part of $x$ reaches the part of $y$ in the output DAG, including when the parts are equal.

\subsection{Constructing the parts}

At a recursive call on $X$ restrict the explicit edges to $X$ and each block to its base induced on $X$. Reinitialize the operations on those bases. Such a restriction may lose implicit edges. Every path remaining is valid in $G$. Singletons finish immediately. Write $t=|X|$ and use distances in the restricted graph for this call.

Estimate for every vertex the fractions of $X$ in its incoming and outgoing balls of radius $D_0$. Take $C_4\log(2n)$ uniform samples with replacement and search from them in both directions. A vertex counts samples reaching it for the incoming estimate and samples it reaches for the outgoing estimate. Chernoff bounds and a union bound give simultaneous additive error at most $0.05$ with high probability.

\para{A large intersection}
If some vertex has both estimates at least $0.7$, use it as a center. Choose independent uniform integer radii from $D_0$ through $2D_0$ for its incoming and outgoing balls $I_c,O_c$. Form the ordered children
\begin{equation}\label{eq:children}
          I_c\setminus O_c,\qquad I_c\cap O_c,\qquad
          X\setminus(I_c\cup O_c),\qquad O_c\setminus I_c .
\end{equation}
Each ball has size at least $0.65t$, so their intersection has size at least $0.3t$. Finish the intersection as a part with this center and recurse concurrently on the other nonempty sets. The two paths between the center and a member may leave the finished part.

\para{A union of small balls}
Otherwise at least half the vertices have estimate below $0.7$ in one common direction. Fix an order of all such centers in that direction. Every radius-$D_0$ ball on this list has at most $0.75t$ members. Draw independent radii $R_i$ with geometric tails, capped at $D_0$, using
\[
         \Pr[R_i\ge j]=(1-p_0)^j \quad (0\le j\le D_0),
               \qquad p_0=C_5\log(2n)/D_0\in(0,1).
\]
Take the shortest prefix whose union $Z$ has at least $0.1t$ members. It exists because every ball contains its center. The last ball adds at most $0.75t$ members, so $|Z|\le 0.85t$. Put $Z$ last for outgoing balls and first for incoming balls. Recurse on both sides.

Test a prefix by one search through time $D_0$ with release time $D_0-R_i$ at center $i$, reversing the graph for incoming balls. Binary search finds the first sufficient prefix. For the probability analysis, inclusion of index $i$ in the prefix depends only on radii preceding $i$. This remains true when the prefix is found by binary search.

The radii can be sampled by inverting the tail probabilities, using binary search on the polynomial support and repeated squaring. Arithmetic to a sufficiently large constant times $\log n$ bits of precision gives an arbitrarily small inverse-polynomial coupling error for the entire computation. Indeed the error in a product on $[0,1]$ is at most the sum of the input errors plus the rounding error. Repeated squaring thus amplifies a unit rounding error by at most a polynomial in the largest exponent. A union bound over all potential integer thresholds accounts also for rounding a uniform variate.

Check the stated size reductions and signal failure on imbalance. The recursion has $O(\log n)$ depths. At one depth, calls are disjoint on vertices and on the incidences of each base. The estimation searches have polylogarithmic overlap. Each prefix test is a single search per call. Hence \lemref{lem:metric} gives the desired work and span over the decomposition.

\subsection{An explicit DAG on the parts}\label{sec:copies}

Keep every explicit edge whose endpoints first separate into forward-ordered children, relabeling its endpoints by their final parts. For a current block $D$ meeting two different children $X_i,X_j$ with $i<j$, include a separate copy of the \emph{entire current base} of $D$ for this pair of children. For every $x\in X_i\cap V(D)$ add an edge from $\mathcal P(x)$ to its copy. For every $y\in X_j\cap V(D)$ add an edge from its copy to $\mathcal P(y)$. There are no other edges entering or leaving this copy. Store the original endpoint identifiers until final parts are known.

Order the children consecutively and place each copy in its base topological order just after the earlier child's interval and before the next child. Multiple copies in one position may be ordered arbitrarily. This gives a topological order of $Q$. Every forward separation of an implicit edge present at this split is represented by a path, even if its base witness visits several children. A traversal through a copy uses a genuine base path. Between two traversals incident to the same part, its center joins the respective endpoints in $G$. This proves the asserted implication for paths of $Q$.

There are at most four children per split, so each block contributes a constant number of copies per call. At each depth their vertices and connecting edges are linear in the surviving incidences and their internal edges are linear in the surviving base edges. Copies are used only in the output DAG. The recursive ball searches use the induced bases inside each child. This proves the size bounds.

\subsection{Probability of preserving an implicit edge}\label{sec:preserve}

Fix an edge $(x,y)$ of the represented graph before the partition. For an implicit edge take the vertex set $A$ of one witnessing base path, including its endpoints. For an explicit edge take $A=\{x,y\}$. Follow this witness until the endpoints finish together, separate, or the witness is lost. In a call that still contains the witness, every vertex of $A$ is within one forward step of $x$ and can reach $y$ in at most one step.

For an outgoing ball or union of outgoing balls $Z$, consider just the two bad events
\begin{equation}\label{eq:bad}
              \{x\in Z,\ A\nsubseteq Z\},
                        \qquad
              \{A\cap Z\ne\varnothing,\ y\notin Z\}.
\end{equation}
For an incoming ball or union exchange $x$ and $y$. Outside these events membership in an outgoing ball can only increase from $x$ to $y$, and membership in an incoming ball can only decrease. If memberships agree at both endpoints they agree throughout $A$. In~\eqn{eq:children} these two monotonicities imply forward separation or common membership. In particular a transition between the two middle children is impossible in either direction. The same conclusion holds for the two-child split. A forward separation is accounted for by the edges or copies of \secref{sec:copies}. If both endpoints remain in one child, the full witness survives its restriction.

For a uniform outgoing radius the first event of~\eqn{eq:bad} is possible at only one integer radius. Once the ball reaches $x$, one further step contains all of $A$. Likewise once any member of $A$ is reached, one further step contains $y$. Infinite distances cause no extra case. Thus each event has probability at most $1/(D_0+1)$, and the same argument applies in reverse.

For a geometric prefix, first use uncapped radii. For the first event consider the first included ball hitting $x$. For the second consider the first included ball hitting any member of $A$. Conditional on the earlier history, inclusion of this ball in the prefix is already decided. Conditional also on the required hit, its radius extends at least one step beyond the minimum hitting radius with probability $1-p_0$. This follows from the geometric tail, including a minimum radius of zero. Summing over the disjoint choices of the first hit bounds the two probabilities together by $2p_0$. Coupling to the capped radii adds at most $t(1-p_0)^{D_0}$ per call.

Choose $C_5$ large enough for the cap errors, then $C_3$ large enough to sum the uniform and geometric bounds over $O(\log n)$ depths with slack in~\eqn{eq:loss}. Estimation, sampling and search errors can be made smaller than this slack since $P$ is polynomially bounded. This proves \lemref{lem:partition}. The estimate is independent of $|A|$.

\clearpage
\section{Implementation details}\label{sec:implementation}

\subsection{Input reduction and parallel operations}

Let $n_0,m_0$ be the numbers of input vertices and edges. Remove loops and duplicate edges by sorting, then sort the remaining endpoints together with $s_0$. Number the distinct vertices consecutively and store the inverse map. Every omitted vertex is isolated and different from the source. The reduction takes $\soft(m_0+1)$ work and polylogarithmic span in $2n_0$, including the case of an empty edge list. It yields $n\le 2m+1$ and $m\le n^2$.

If $n\le n_0^{1/5}$, an ordinary graph search takes $O(n+m)=O(m_0+1)$ work and $O(n_0^{2/5})$ span. Otherwise $\log(2n_0)=O(\log(2n))$. In this case we may set the exponent in each high-probability bound in terms of $n$ to be five times the desired exponent for $n_0$. Returning the original identifiers takes one lookup per reported vertex.

We combine simultaneous updates by sorting and segmented reduction. For batched dictionary operations, a binary trie stores only occupied keys and their prefixes. Sort the missing prefixes of a batch, allocate one node per distinct prefix, and link the new nodes to their parents. Absent keys have a default value. With logarithmic word size a batch of $a$ operations takes $\soft(a)$ work and polylogarithmic span.

\subsection{Degree reduction in the ordered DAG}\label{sec:degree}

Consider the ordered DAG of \secref{sec:ordered}, with $\soft(n)$ vertices and $\soft(Rn)$ edges. Put $\Delta=\max\{3,R\}$. At a vertex $v$ partition the incoming edges into groups of at most $\Delta$ edges. Assign each group to a leaf of a binary tree directed toward a representative of $v$. Use a second tree directed away from the representative for the outgoing groups. An empty list requires no tree. The two trees use $O(1+\deg(v)/\Delta)$ vertices and internal edges. Each leaf is incident to at most $\Delta$ external edges. Replacing $v$ by the topologically ordered vertices of its two trees gives a topological order of the expanded DAG.

Any path through $v$ lifts to a path through its representative. Conversely, contracting the two trees at each vertex maps every path between representatives to a walk in the original DAG. Summing the size bound over all vertices gives $\soft(n)$ vertices of maximum total degree $O(R)$. Sorting the incidence lists and constructing all trees in parallel uses $\soft(Rn)$ work and polylogarithmic span.

\subsection{Random choices and the work budget}\label{sec:budget}

A uniform permutation is obtained by sorting independent random keys and resampling on ties. Taking the key range to be a sufficiently large polynomial in $n$ makes a tie unlikely even after a union bound over all calls. For a coin with prescribed probability $p$, compare a uniform integer on a grid of size $2^k$ against $\lfloor 2^kp\rfloor$, with $k=O(\log n)$. Coupling to the ideal coin by the same uniform draw gives a disagreement probability of at most $2^{-k}$. Choosing the constant in $k$ large enough covers the polynomial number of draws made before the work limit.

Maintain a compact list of active operations. Before issuing a batch, compute its size by reductions and prefix sums, saturating counts at the budget plus one. Stop if the requested size exceeds the remaining allowance. An inactive computation rejoins the list when its dependencies have finished. Scheduling $a$ active operations requires $\soft(a)$ work and polylogarithmic span. The strict span inequality in \secref{sec:final} absorbs this overhead.


\begin{thebibliography}{HLMT26}
\setlength{\parskip}{0pt}\setlength{\parsep}{0pt}
\setlength{\itemsep}{5.2pt plus .3ex}
\bibitem[ABC$^{+}$24]{ABC}
V.~Ashvinkumar, A.~Bernstein, N.~Cao, C.~Grunau, B.~Haeupler, Y.~Jiang, D.~Nanongkai, and H.-H.~Su.
\href{https://doi.org/10.4230/LIPIcs.ESA.2024.13}{Parallel, distributed, and quantum exact single-source shortest paths with negative edge weights.}
In \emph{32nd European Symposium on Algorithms (ESA)}, pages 13:1--13:15, 2024.

\bibitem[ABGS26]{ABGS}
V.~Ashvinkumar, A.~Bernstein, M.~Probst Gutenberg, and T.~Saranurak.
\href{https://doi.org/10.4230/LIPIcs.ICALP.2026.15}{Parallel reachability and shortest paths on non-sparse digraphs: Near-linear work and sub-square-root depth.}
In \emph{53rd International Colloquium on Automata, Languages, and Programming (ICALP)}, pages 15:1--15:22, 2026.

\bibitem[Cac23]{Cac}
M.~C\'aceres.
\href{https://doi.org/10.4230/LIPIcs.ICALP.2023.31}{Minimum chain cover in almost linear time.}
In \emph{50th International Colloquium on Automata, Languages, and Programming (ICALP)}, pages 31:1--31:12, 2023.

\bibitem[CGJT26]{CGJT}
M.~C\'aceres, A.~Grigorjew, W.~P.~Jiamjitrak, and A.~I.~Tomescu.
\href{https://doi.org/10.4230/LIPIcs.ESA.2026.108}{Maximum coverage $k$-antichains and chains: A greedy approach.}
In \emph{34th European Symposium on Algorithms (ESA)}, pages 108:1--108:23, 2026.

\bibitem[Fin18]{Fin}
J.~T.~Fineman.
\href{https://doi.org/10.1145/3188745.3188926}{Nearly work-efficient parallel algorithm for digraph reachability.}
In \emph{Proc. 50th Annual ACM SIGACT Symposium on Theory of Computing (STOC)}, pages 457--470, 2018.

\bibitem[HJS26]{HJS}
B.~Haeupler, Y.~Jiang, and T.~Saranurak.
\href{https://doi.org/10.1137/1.9781611978964.30}{Reducing shortcut and hopset constructions to shallow graphs.}
In \emph{Proc. 2026 SIAM Symposium on Simplicity in Algorithms (SOSA)}, pages 385--393, 2026. Full version, \arxiv{2508.20302}.

\bibitem[HRZ26]{HRZ}
B.~Haeupler, A.~Roeyskoe, and Z.~Zhang.
\href{https://doi.org/10.4230/LIPIcs.ICALP.2026.105}{Better diameter bounds for efficient shortcuts and a structural criterion for constructiveness.}
In \emph{53rd International Colloquium on Automata, Languages, and Programming (ICALP)}, pages 105:1--105:23, 2026.

\bibitem[HLMT26]{HLMT}
G.~Hoppenworth, G.~Z.~Li, S.~Mahabadi, and J.~Tarnawski.
Semi-streaming reachability and shortest paths in $n^{1/3+o(1)}$ passes.
Preprint, 2026. \arxiv{2611.05061}.

\bibitem[JLS19]{JLS}
A.~Jambulapati, Y.~P.~Liu, and A.~Sidford.
\href{https://doi.org/10.1109/FOCS.2019.00098}{Parallel reachability in almost linear work and square root depth.}
In \emph{Proc. 60th IEEE Symposium on Foundations of Computer Science (FOCS)}, pages 1664--1686, 2019.

\bibitem[KP22]{KP22}
S.~Kogan and M.~Parter.
\href{https://doi.org/10.1137/1.9781611977073.55}{New diameter-reducing shortcuts and directed hopsets: Breaking the barrier.}
In \emph{Proc. 33rd Annual ACM--SIAM Symposium on Discrete Algorithms (SODA)}, pages 1326--1341, 2022.

\bibitem[KP23]{KP23}
S.~Kogan and M.~Parter.
\href{https://doi.org/10.1137/1.9781611977554.ch9}{Faster and unified algorithms for diameter reducing shortcuts and minimum chain covers.}
In \emph{Proc. 34th Annual ACM--SIAM Symposium on Discrete Algorithms (SODA)}, pages 212--239, 2023.

\bibitem[KP24]{KP24}
S.~Kogan and M.~Parter.
\href{https://doi.org/10.4230/LIPIcs.ESA.2024.80}{The algorithmic power of the Greene--Kleitman theorem.}
In \emph{32nd European Symposium on Algorithms (ESA)}, pages 80:1--80:14, 2024.

\bibitem[UY91]{UY}
J.~D.~Ullman and M.~Yannakakis.
\href{https://doi.org/10.1137/0220006}{High-probability parallel transitive-closure algorithms.}
\emph{SIAM Journal on Computing}, 20(1):100--125, 1991.

\bibitem[Wic26]{Wice}
A.~Wice.
Maximum flow and minimum-cost flow in near-linear time.
Preprint, December 2026. \arxiv{2612.21496}.

\bibitem[WCH$^{+}$14]{Wu}
H.~Wu, J.~Cheng, S.~Huang, Y.~Ke, Y.~Lu, and Y.~Xu.
\href{https://doi.org/10.14778/2732939.2732945}{Path problems in temporal graphs.}
\emph{Proceedings of the VLDB Endowment}, 7(9):721--732, 2014.
\end{thebibliography}
\end{document}